\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[letterpaper,hmargin=1.045in,top=1.02in,bottom=1.01in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{enumitem}
\usepackage[bookmarksnumbered=true,hidelinks,pdfencoding=auto,psdextra]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\setlist{leftmargin=1.85em,topsep=.25em,itemsep=.2em,parsep=0pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem*{thmA}{Theorem~A}
\newtheorem*{thmB}{Theorem~B}
\newtheorem*{thmC}{Theorem~C}
\newtheorem*{thmD}{Theorem~D}
\newtheorem*{thmE}{Theorem~E}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\del}{\smallsetminus}
\newcommand{\ol}{\overline}
\newcommand{\casehead}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\newcommand{\U}{\mathcal U}
\title[Polynomial avoidance and basis deletion]{Polynomial avoidance and basis deletion\\
on the rational normal curve}
\author{Amir Jafari}
\address{Department of Mathematics, New Uzbekistan University, Tashkent, Uzbekistan}
\email{a.jafari@newuu.uz}
\date{}
\hypersetup{pdftitle={Polynomial avoidance and basis deletion on the rational normal curve},
pdfauthor={Amir Jafari},pdfdisplaydoctitle=true,
pdfsubject={Products of evaluation forms on the rational normal curve, polynomial avoidance,
Alon--Tarsi bases and modulo-3 orientations},
pdfkeywords={Polynomial avoidance, rational normal curve, Alon--Tarsi basis,
Combinatorial Nullstellensatz, Reed--Solomon code, modulo orientation, nowhere-zero flow}}
\begin{document}
\begin{abstract}
We compute a product of evaluation forms on the rational normal curve
over $\F_q$ modulo the $q$th powers of the variables. In degree $r$
the product with multiplicity $r$ reduces to a single monomial with
an explicit coefficient. If $1\le r<q$ and the binomial coefficients in row $r$ are
nonzero in the field, then for any $r$ forbidden values at each input,
at least $q-r$ polynomials of degree at most $r$ avoid all the forbidden
values. In higher degree the avoiding polynomials determine every
polynomial of degree below $q-r$ in their coefficients. This threshold
is sharp. We also classify the deletions giving a nonzero top coefficient
for repeated columns of the curve over prime power fields.
For a list that admits one successful basis deletion we bound the
loss in degree after arbitrary further restrictions.
In graphs, three edge-disjoint spanning trees suffice to choose one
spanning tree whose every orientation extends for every ternary
boundary. When $D$ additional edges are needed to pack three trees,
we obtain a signed-count polynomial of degree at most $\floor{D/2}$.
\end{abstract}

\maketitle

\section{Introduction}\label{intro}
Let $q=p^a$ with $p$ prime, and let $k\ge1$. This paper rests on one
computation in the truncated ring
\[
 B_{q,k}=\F_q[X_0,\ldots,X_k]/(X_0^q,\ldots,X_k^q),
\]
namely that of the product of the evaluation forms
\[
 L_t=\sum_{i=0}^kt^iX_i\qquad(t\in\F_q),
\]
each taken with multiplicity $r$. The coefficient vectors of these forms are
the points of the rational normal curve of degree $k$.
Section~\ref{sec:curve-intro} states the result. We apply it to polynomials
that avoid prescribed values (Section~\ref{sec:avoid-intro}), to the deletion
of columns in the sense of the Alon--Tarsi basis conjectures
(Section~\ref{sec:delete-intro}) and to additive bases with two-element lists
(Section~\ref{sec:cube-intro}). Section~\ref{sec:tree-intro} concerns graphs.
There the curve plays no role. The duality lemma of Section~\ref{deletion}
turns a nonzero coefficient into orientations in which a spanning tree, chosen
in advance, may be oriented arbitrarily.

\subsection{The product of the evaluation forms}\label{sec:curve-intro}
For $1\le r<q$ put
\[
 P_r=\prod_{t\in\F_q}L_t^r,\qquad
 C_r=(-1)^{r(r+1)/2}\prod_{j=0}^r\binom rj ,\qquad
 w=q-r-1,
\]
and $C_0=1$. The digit condition used below is
\begin{equation}\label{row}
        \binom rj\ne0\quad\text{in }\F_q\qquad(0\le j\le r),
\end{equation}
that is, $C_r\ne0$ in $\F_q$. Equivalently, $r+1=cp^b$ with $1\le c<p$ and
$b\ge0$. Indeed, writing $r=\sum_i r_i p^i$ gives
$(1+z)^r=\prod_i(1+z^{p^i})^{r_i}$, and all powers from $0$ to $r$ occur
exactly when each digit below the leading digit of $r$ is $p-1$. In
particular, \eqref{row} holds for all $r<p$.

\begin{theorem}\label{curvemain}
Let $1\le r<q$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $k=r$ we have $P_r=C_rX_0^r(X_1\cdots X_r)^{q-1}$ in $B_{q,r}$.
\item Assume \eqref{row} and let $k\ge r+1$. In $B_{q,k}$, multiplication by
$P_rX_k^r$ is injective on the forms of degree at most $w$, and it is not
injective in degree $w+1$.
\end{enumerate}
\end{theorem}

Part (i) is Proposition~\ref{collapse} and part (ii) is
Proposition~\ref{inject}. The form $X_k$ is the evaluation form at the point at
infinity, so (ii) concerns all $q+1$ points of the projective curve. Both parts
rest on the substitution $X_j=e_{k-j}(z_1,\ldots,z_k)$ by elementary symmetric
functions. It factors all evaluation forms at once, as $L_t=\prod_i(z_i+t)$,
and it turns $P_r$ into $\prod_i(z_i^q-z_i)^r$. The coefficient of the top
monomial becomes a coefficient of an alternating polynomial
(Lemma~\ref{extract}). In (i) a single term of the expansion contributes, and
its coefficient is $C_r$.

\subsection{Avoiding forbidden values}\label{sec:avoid-intro}
For every $t\in\F_q$ fix a set $D_t\subseteq\F_q$ of at most $r$ forbidden
values. Write
\[
 h_x(t)=\sum_{j=0}^k x_jt^j,\qquad
 \U_k=\{x\in\F_q^{k+1}: h_x(t)\notin D_t\text{ for all }t\in\F_q\}.
\]
We count polynomials by their coefficient vectors, even when $k\ge q$.
For the projective version we set $h_x(\infty)=x_k$ and write
$\U_k^\infty=\{x\in\U_k:x_k\notin D_\infty\}$, where $|D_\infty|\le r$.

\goodbreak
\begin{thmA}
Assume \eqref{row} and let $0\le d\le w$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In degree at most $r$, at least $q-r-d$ polynomials avoid all lists
and any $d$ additional points of $\F_q^2$. More generally, if $G$ has
degree $d$ in the coefficients and $[X_0^d]G\ne0$, then at least $q-r-d$
vectors in $\U_r$ satisfy $G(x)\ne0$.
\item Let $k\ge r+1$. Every nonzero polynomial $G$ of total degree at most $d$
in the coefficients is nonzero on at least $(q-r-d)q^{k-r}$ points of $\U_k$.
Even on $\U_k^\infty$, evaluation is injective on polynomials of degree at most $w$.
\item For $k\ge r+1$ we have
\begin{equation}\label{strongcount}
 |\U_k|\ \ge\ q^{k-r-1}
       \left(2\binom{q+1}{r+2}+(r-1)\binom q{r+1}\right).
\end{equation}
\end{enumerate}
\end{thmA}

By (ii), the set $\U_k^\infty$ lies on no hypersurface of degree at most $w$ in
$\F_q^{k+1}$. Avoiding $(t,a)$ means $h_x(t)\ne a$. Part (i) allows any $d$
affine hyperplanes whose linear parts are nonzero on the constant polynomial
$1$. To prescribe an allowed value at $t_0$, enlarge $D_{t_0}$ to size $r$
while keeping that value allowed, and exclude the other $w$ allowed values
there. More generally, any $k-r+1$ distinct inputs can be assigned arbitrary
allowed values in degree at most $k$ (Theorem~\ref{jets}).

The covering and interpolation thresholds are sharp. If $|D_{t_0}|=r$,
the $q-r$ allowed values at $t_0$ give a cover by parallel hyperplanes.
The product of their defining equations is a nonzero polynomial of degree
$q-r$ vanishing on $\U_k$. For $k=r$, part (i) rules out smaller covers
by hyperplanes of the specified kind. For $k\ge r+1$, part (ii) rules out
any smaller cover, even for $\U_k^\infty$. The bound \eqref{strongcount}
is attained for $r=1$ and $k=2$ by a suitable list system.

Two reformulations may be useful. For $k<q$, evaluation identifies $\U_k$ with
the words of the Reed--Solomon code of length $q$ and dimension $k+1$ that
avoid the prescribed symbols in every position. Thus, given any $r$ words of
length $q$, at least $q-r$ words of the Reed--Solomon code of dimension $r+1$
differ from each of them in every position. Geometrically, a set of points of
the affine plane over $\F_q$ with at most $r$ points on each vertical line
misses the graphs of at least $q-r$ polynomials of degree at most $r$.

For $r=2$ the existence of an avoiding quadratic polynomial over a prime field
appears in the fourth solution to Problem N6 of the 2024 International
Mathematical Olympiad shortlist \cite[pp.~108--109]{IMO}, which uses three-wise
independence. To see why degree one does not suffice, take the forbidden functions $0$ and
$t$. Every nonconstant affine polynomial has a zero, and every constant agrees
with $t$ somewhere. The probabilistic argument also gives a count in even
characteristic, where the prescription of a value fails
(Proposition~\ref{quad}).

For instance, over $\F_{25}$ two forbidden functions leave at least $23-d$
polynomials of degree at most two after $d\le22$ further point exclusions.
The avoiding polynomials of degree at most three determine every polynomial of
degree at most $22$ in their four coefficients, so there are at least
$\binom{26}4=14\,950$ of them, and \eqref{strongcount} raises this to
$32\,200$. Theorem~\ref{support} gives the corresponding bound when a
polynomial test must also be nonzero.

\begin{cor}[Further exclusions]\label{extra}
If \eqref{row} holds, $k\ge r+1$ and $G\ne0$ has degree $\delta\le w$, then
the points of $\U_k^\infty$ where $G$ is nonzero determine all polynomials of
degree at most $w-\delta$. In particular there are at least
$\binom{k+1+w-\delta}{k+1}$ such points.
\end{cor}
\begin{proof}
For distinct $f,g$ of degree at most $w-\delta$, apply Theorem~A(ii) to
$G(f-g)$. The dimension bound follows from injectivity.
\end{proof}

\subsection{Deleting columns}\label{sec:delete-intro}
For a list $A$ of columns of height $m$ over $\F_p$ put
\[
 L_v=v^{\mathsf t}X,\qquad P_A=\prod_{v\in A}L_v,\qquad
 \tau_m(F)=[(X_0\cdots X_{m-1})^{p-1}]F ,
\]
where $X=(X_0,\ldots,X_{m-1})^{\mathsf t}$ and $[X^\alpha]F$ denotes a
coefficient. A list of $m(p-1)$ columns with $\tau_m(P_A)\ne0$ is called an
\emph{Alon--Tarsi basis} \cite{ALM,DeVos}. The coefficient equals the
permanent obtained by repeating each row $p-1$ times, divided by
$((p-1)!)^m$. By the Combinatorial Nullstellensatz \cite{Alon}, an
Alon--Tarsi basis represents every vector of $\F_p^m$ with coefficients taken
from arbitrary two-element sets, one set for each column
(Lemma~\ref{duality}). In particular it is an additive basis in the sense of
\cite{JLPT,ALM}. The strong Alon--Tarsi basis conjecture of DeVos
\cite[Conjecture~3.4]{Matrix} asks whether, over a field of characteristic $p$,
one can delete a basis from any union of $p$ bases and leave an Alon--Tarsi
basis. We call such a deletion \emph{successful}.

\begin{thmB}
Let $1\le m<p$. Take $m$ labelled copies of each column
$v_t=(1,t,\ldots,t^{m-1})^{\mathsf t}$, $t\in\F_p$. Delete any $m$ of these $mp$ columns,
and let $a_t$ be the number of copies of $v_t$ that are left. Then
\begin{equation}\label{all}
       \tau_m\left(\prod_{t\in\F_p} L_{v_t}^{a_t}\right)
                =(-1)^m\,C_{p-1-m}\prod_{t\in\F_p} a_t!\ \ne0 .
\end{equation}
Thus every deletion of $m$ columns leaves an Alon--Tarsi basis. In particular each of
the $\binom pm m^m$ labelled bases is a successful deletion.
\end{thmB}

The list of Theorem~B is a union of $p$ bases. Arrange the parameters $t$ in a
cyclic order and take the $p$ cyclic windows of length $m$. Each window is a
Vandermonde basis, and each parameter occurs in $m$ windows. The existence of
one successful deletion for this list can also be derived from the
cyclic-order criterion \cite[Proposition~7.3]{Strong}. Theorem~B adds that
every deletion of $m$ columns succeeds, including deletions of dependent
columns, and it gives the coefficient. Its proof applies
Theorem~\ref{curvemain}(i) in coordinates on the kernel of the Vandermonde
matrix.

Through Lemma~\ref{duality}, Theorem~B has a form with lists, which
Theorem~\ref{moments} proves directly over $\F_q$ and with a count. Let $V$ be
the matrix with the $q$ columns $v_t$, $t\in\F_q$, and assume \eqref{row} for
$r=q-1-m$. If sets $S_t\subseteq\F_q$ satisfy
$\delta=\sum_t\max(0,m+1-|S_t|)\le m$, then every $y\in\F_q^m$ can be written
as $\sum_ta_tv_t$ with $a_t\in S_t$, in at least $m+1-\delta$ ways. Thus the
first $m$ moments $\sum_tt^ja_t$ of a function chosen from the lists $S_t$ can
be prescribed. For $m=1$ and $q=p$ this is a case of the Cauchy--Davenport
theorem.

Over $\F_q$ we take $m$ copies of each of the $q$ columns, with $1\le m<q$,
and the coefficient at exponent $q-1$ in each variable. It depends only on the
multiset of deletion multiplicities, and Theorem~\ref{qdelete} gives it in
closed form. It is nonzero for \emph{every} deletion if and only if $m<p$, and
for a basis deletion if and only if $m=cp^b$ with $1\le c<p$
(Corollary~\ref{cor:q-delete}). The analogue of DeVos's conjecture with $q$
bases and exponent $q-1$ therefore fails already in this family. Over $\F_9$,
for example, no basis deletion succeeds when $m=4$, and no deletion at all when
$m=7$. DeVos's conjecture itself concerns $p$ bases and exponent $p-1$.

Section~\ref{lists} applies deletion to linear systems with lists. A basis
whose deletion succeeds can be fixed before the lists and the target are known
(Lemma~\ref{reserve}). When any $m$ directions are independent, the deleted
directions can be partly prescribed (Theorem~\ref{uniformdel}). For every
$M\in\mathrm{GL}_m(\F_p)$ whose square minors are all nonzero, and for every
$M$ of order at most three \cite[Theorem~A]{Strong}, Corollary~\ref{discount}
then gives $x$ such that the entries of $x$ and of $Mx$ lie in prescribed
lists of the sizes in DeVos's matrix choosability conjecture
\cite{Matrix,West}. Moreover the lists may be one element smaller at $m$
positions chosen in advance.

\subsection{Additive bases after deletion}\label{sec:cube-intro}
Theorem~B has a form in which the coefficients come from two-element sets.
Let $1\le m<p$, and index $mp$ binary coordinates by the labelled columns
$u_i$ of Theorem~B. At each coordinate $i$ choose two distinct scalars
$a_i^0,a_i^1\in\F_p$, and color a vertex $\varepsilon\in\{0,1\}^{mp}$ of the
cube by
\[
                 \chi(\varepsilon)=\sum_i a_i^{\varepsilon_i}u_i\ \in\F_p^m .
\]
A \emph{face} of codimension $c$ is obtained by fixing $c$ of the bits. The
other bits are \emph{free}. For a face $F$ and a color $y$ let
$s_F(y)\in\F_p$ be the number of vertices of $F$ of color $y$ with an even
number of free bits equal to one, minus the number with an odd number.

\begin{thmC}
Every face of codimension $m$ contains vertices of all $p^m$ colors, and on such a
face $s_F$ is a nonzero constant. More generally, let $F$ be a face of codimension $m+j$,
where $0\le j\le m(p-1)$. Then $s_F$ is a polynomial function of $y$ whose reduced form has
degree exactly $j$. Consequently, writing $j=a(p-1)+b$ with $0\le b<p-1$, at least
$(p-b)p^{m-a-1}$ colors have a nonzero signed count on $F$ if $a<m$, and at least one if
$a=m$. For $j=1$ exactly $p^{m-1}$ colors have signed count zero.
\end{thmC}

Fixing $m$ bits deletes $m$ columns and translates the target. The first
assertion of Theorem~C therefore says that after the deletion of any $m$ of the
$mp$ columns, the remaining $m(p-1)$ columns represent every vector of
$\F_p^m$ with coefficients from arbitrary two-element sets, one set for each
column. In particular they still form an additive basis. The other assertions
describe how the signed counts behave when more bits are fixed. For $p=7$ and
$m=3$, all $343$ colors occur after any three bits of the $21$-cube are fixed.
After four bits are fixed the signed count is zero for exactly $49$ colors,
and after five bits are fixed at least $245$ colors still have a nonzero
signed count.

\goodbreak
\subsection{Orientations with a prescribed spanning tree}\label{sec:tree-intro}
The last application concerns connected loopless multigraphs. A
\emph{preorientation} of a subgraph is an orientation of its edges.

\goodbreak
\begin{thmD}
Let $G$ be the union of $p$ edge-disjoint spanning trees. Suppose
$p\in\{2,3\}$ or $|V(G)|\le p+2$. There is a spanning tree $T$ with
the following properties. If desired, $T$ may be required to contain
any one specified edge.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $b\in\F_p^{V(G)}$ with $\sum_v b_v=|E(G)|$ in $\F_p$,
every preorientation of $T$ extends to an orientation of $G$ with
$d^+(v)\equiv b_v\pmod p$ at every vertex. For each $b$ there are at
least $2^{|V(G)|-1}$ such orientations in total as the preorientation varies.
\item Fix a reference orientation of $G$. For arbitrary prescribed values in $\F_p$ on the
edges of $T$, arbitrary two-element lists on the other edges, and vertex demands in $\F_p$
summing to zero, values can be chosen from the lists so that the net outflow at every vertex
equals its demand.
\item Orient the edges of $G-T$ arbitrarily and prescribe a forbidden difference
$a_{uv}\in\F_p$ on each of them. There is a labeling $\phi$ of the vertices by $\F_p$ with
$\phi(v)-\phi(u)\ne a_{uv}$ on every edge $uv$ of $G-T$.
\end{enumerate}
\end{thmD}

For $p=3$ and $b_v\equiv2\deg(v)$, the orientations in (i) correspond
bijectively to nowhere-zero $\F_3$-flows with respect to a fixed orientation.
Indeed their signed imbalances are $2d^+(v)-\deg(v)\equiv0$. Taking in (ii) the
lists $\F_3\del\{f(e)\}$ off $T$, and values different from $f(e)$ on $T$, shows
that $G$ is $\mathbb Z_3$-connected in the sense of Jaeger, Linial, Payan and
Tarsi \cite{JLPT}. That is, for every $f\colon E(G)\to\F_3$ and all demands
summing to zero there is a flow with these demands and with $\phi(e)\ne f(e)$
on every edge.

Jaeger, Linial, Payan and Tarsi conjectured that every $5$-edge-connected graph
is $\mathbb Z_3$-connected \cite{JLPT}. Thomassen proved this for
$8$-edge-connected graphs \cite{Thomassen}, and Lov\'asz, Thomassen, Wu and
Zhang for $6$-edge-connected graphs \cite{LTWZ}. Han, Lai and Li proved it for
graphs with four edge-disjoint spanning trees \cite{HLL}, and Hasanvand showed
that the case of three trees would follow from the conjecture of
\cite{JLPT} (see \cite{Has}). The case of three trees is
\cite[Theorem~8]{Modular}, which more generally realizes every compatible
outdegree prescription modulo $q$ in a graph with $q$ edge-disjoint spanning
trees. By the theorem of Nash-Williams and Tutte \cite{NW,Tutte} a
$6$-edge-connected graph contains three edge-disjoint spanning trees.
Theorem~D gives a second proof of the ternary case, by the polynomial method,
and adds the tree $T$, which is chosen before the prescription and may be
oriented arbitrarily.

There is also a guarantee for specified edges. In a $6$-edge-connected
graph every orientation of any four edges extends for every ternary
boundary (Corollary~\ref{flowcor}). The case of three edges follows
from \cite[Theorem~12]{ModularOne}. We also record the lower bound
$2^{|E|-2|V|+2}$ on the number of ternary orientations for each attainable
boundary. This count follows from the grid argument alone, as explained
in Section~\ref{sec:flows}. For related exponential bounds on nowhere-zero
flows see Dvo\v{r}ák, Mohar and \v{S}ámal~\cite{DMS}.

For $p\ge5$ and $|V(G)|\le p+2$ the tree of Theorem~D comes from the lifting
criterion of \cite{Strong}. For all primes, Theorem~\ref{trees} counts suitable
trees in a family of graphs built one vertex at a time.

\subsection{What remains after arbitrary losses}\label{sec:reserve-intro}
In Theorem~B every deletion of $m$ positions works. Suppose instead
that we know a single basis whose deletion leaves a nonzero top
coefficient. How much of this conclusion survives when some columns
become unavailable? For a list $A$ of $mq$ columns of rank $m$ over
$\F_q$, call a basis $I$ a \emph{reserve at exponent $q-1$} if
$P_{A\del I}$ is nonzero modulo the $q$th powers of the variables.
At $q=p$ this is exactly the reserve used for Theorem~D.

\begin{thmE}
Suppose $A$ has such a reserve. Delete $D$ arbitrary occurrences and
suppose the remaining list $A'$ still has rank $m$. There is a sublist
$J\subseteq A'$ whose complement in $A'$ is independent and for which
\[
 P_J\ne0\pmod{(X_0^q,\ldots,X_{m-1}^q)},\qquad
 |J|=(q-1)m-k,\qquad
 0\le k\le\floor{\frac{q-2}{q-1}D}.
\]
For $q=p=3$, fix arbitrary values on $A'\del J$ and give each
column of $J$ an arbitrary two-element list. At least $2^k3^{m-k}$
of the $3^m$ targets are represented. The choice of $J$ precedes
all these assignments.
\end{thmE}

For example, a connected graph that needs four additional edges to
pack three spanning trees has a signed-count test of degree at most two
for prescribed boundaries. In the quadratic case two vertex sums
determine the test (Proposition~\ref{graphlow}). The proof of Theorem~E
also treats a drop in rank and gives a count for every prime field.

\subsection{The method}
Section~\ref{curve} proves Theorem~\ref{curvemain}. Section~\ref{counts}
derives Theorem~A with the grid bound of Alon and F\"uredi \cite{AF,Grid}. For
the count \eqref{strongcount} it estimates the ranks of multiplication in all
degrees, by evaluating symmetric polynomials on subsets of the roots of a
single auxiliary polynomial (Proposition~\ref{plateau}).
Section~\ref{deletion} proves Theorem~B by summing a complementary monomial
over the kernel of the Vandermonde matrix (Lemma~\ref{duality}). In a proper
extension field the factorials in this argument can vanish. There we instead
compute a determinant in a quotient of a univariate polynomial ring, and
evaluation at repeated roots accounts for the deletion multiplicities
(Theorem~\ref{qdelete}). Section~\ref{lists} treats linear systems with lists,
and Section~\ref{graphs} proves Theorem~D by removing vertices of small degree
(Lemma~\ref{remove}). Theorem~E follows by extending a surviving
product to a maximal one and using the unused columns as part of
a coordinate system.

\subsection{Related work}
The proofs of Theorems~A--C and of the prime-power classification in
Sections~\ref{curve}--\ref{deletion} are self-contained. They rest on the Combinatorial Nullstellensatz
\cite{Alon} and on the permanent criterion of Alon and Tarsi \cite{AT}. For
arbitrary arrangements, Keevash \cite{Keevash} selects an additive basis of
$(p-1)m$ vectors from $2p-2$ bases of $\F_p^m$, and Zhou \cite{Zhou} obtains an
additive basis even after any $p-1$ deletions from $2p-2$ bases. DeVos's
conjecture holds in dimension at most three \cite[Theorem~A]{Strong}. For the
distinction between selecting a sublist and deleting a basis see
\cite{Matrix,DeVos}.

Products of several bases of linear forms modulo $q$th powers are treated in
\cite{Graded}. We use its injectivity theorem for two bases in
Theorem~\ref{two} and its criterion for directions in general position in
Corollary~\ref{large}. Its graphic case \cite[Proposition~8.3]{Graded} gives
the degree bound of Corollary~\ref{anytree}. Over extension fields,
Proposition~\ref{rectangle} contains the theorem of \cite{Several} on
nowhere-zero points for several linear maps. Section~\ref{graphs} gives a
direct proof of Theorem~D for $p=2,3$ and for certain elimination orders at
every prime. For larger primes the bounded-order case uses the lifting result
of \cite{Strong}.

\goodbreak
\section{The coefficient on the rational normal curve}\label{curve}
Let $k\ge1$. We work in the truncated ring
\[
 B_{q,k}=\F_q[X_0,\ldots,X_k]/(X_0^q,\ldots,X_k^q),\qquad
 D=(k+1)(q-1),\qquad \tau(F)=[(X_0\cdots X_k)^{q-1}]F .
\]
The monomials $X^\alpha$ with all $\alpha_i<q$ form a basis of $B_{q,k}$. Its part of top
degree $D$ is spanned by $(X_0\cdots X_k)^{q-1}$, and $\tau$ is the coordinate on it. For two
basis monomials, $\tau(X^\alpha X^\beta)$ is one if $\alpha_i+\beta_i=q-1$ for all $i$, and
zero otherwise. Hence the pairing $(F,G)\mapsto\tau(FG)$ between the parts of degrees $s$ and
$D-s$ is perfect. In particular a form $F$ of degree $s$ is zero in $B_{q,k}$ if
$\tau(FG)=0$ for every form $G$ of degree $D-s$.

Write $L_t=\sum_{i=0}^kt^iX_i$ for $t\in\F_q$, and $L_\infty=X_k$. The coefficient vectors
of these $q+1$ forms are the points of the rational normal curve of degree $k$. Put
\[
                              P_r=\prod_{t\in\F_q}L_t^r .
\]

\subsection{The substitution}
Let $e_i=e_i(z_1,\ldots,z_k)$ be the elementary symmetric functions, with $e_0=1$. For a
polynomial $F$ in $X_0,\ldots,X_k$ let $\widehat F$ be the result of the substitution
\[
                        X_j=e_{k-j}(z_1,\ldots,z_k)\qquad(0\le j\le k).
\]
Since $\sum_jt^je_{k-j}=\prod_i(z_i+t)$,
\begin{equation}\label{factor}
        \widehat L_t=\prod_{i=1}^k(z_i+t)\quad(t\in\F_q),\qquad \widehat L_\infty=1 .
\end{equation}

\begin{lemma}[Substitution]\label{subst}
For every $s\ge0$ the map $F\mapsto\widehat F$ is a linear isomorphism from the forms of
degree $s$ in $X_0,\ldots,X_k$ onto the symmetric polynomials in $z_1,\ldots,z_k$ of degree
at most $s$ in each variable.
\end{lemma}
\begin{proof}
A monomial $X^\gamma$ of degree $s$ goes to $\prod_je_{k-j}^{\gamma_j}$, which is symmetric
and has degree $\sum_{j<k}\gamma_j\le s$ in each variable. The map is injective, because
setting $X_k=1$ is injective on forms of degree $s$ and $e_1,\ldots,e_k$ are algebraically
independent. Both spaces have dimension $\binom{s+k}k$. For the target this is the number of
partitions with at most $k$ parts, each at most $s$, which index the monomial symmetric
functions in it.
\end{proof}

Let $\Delta=\det(z_i^{j-1})_{i,j=1}^k$ be the Vandermonde determinant. We shall use the
following fact several times. It holds in every characteristic.
\begin{equation}\label{alt}
 \parbox{.86\textwidth}{If $S$ is a symmetric polynomial and two entries of the exponent
 $\gamma$ are equal, then the coefficient of $z^\gamma$ in $\Delta S$ is zero.}
\end{equation}
Indeed, expanding the determinant gives
$[z^\gamma]\Delta S=\sum_\sigma\operatorname{sgn}(\sigma)\,[z^{\gamma-\sigma+1}]S$, where
$(\gamma-\sigma+1)_i=\gamma_i-\sigma(i)+1$. If $\gamma_a=\gamma_b$, composing $\sigma$ with
the transposition of $a$ and $b$ pairs the terms. The two terms of a pair have opposite signs,
and equal coefficients by the symmetry of $S$.

\begin{lemma}[Coefficient formula]\label{extract}
For every form $F$ of degree $D$,
\begin{equation}\label{alternating}
               \tau(F)=\Bigl[\,\prod_{i=1}^k z_i^{qi-1}\Bigr]\Delta\widehat F.
\end{equation}
In particular, for nonnegative integers $m_t$, $t\in\F_q\cup\{\infty\}$, with
$\sum_tm_t=D$,
\[
 \tau\Bigl(\prod_t L_t^{m_t}\Bigr)=
     \det\Bigl([z^{qj-i}]\prod_{t\in\F_q}(z+t)^{m_t}\Bigr)_{i,j=1}^k .
\]
\end{lemma}
\begin{proof}
Both sides of \eqref{alternating} are linear in $F$. Every monomial of degree $D$ other than
$(X_0\cdots X_k)^{q-1}$ is divisible by some $X_j^q$. It therefore suffices to show that the
right side vanishes for $F=X_j^qF_0$ and equals one for $F=(X_0\cdots X_k)^{q-1}$.

\casehead{Multiples of $X_j^q$}
Let $F=X_j^qF_0$. Since $q$ is a power of $p$, we have
$\widehat F=e_{k-j}(z_1^q,\ldots,z_k^q)\widehat F_0$. By Lemma~\ref{subst} the individual
degrees of $\Delta\widehat F_0$ are at most $(k-1)+(D-q)=kq-2$. A monomial of
$e_{k-j}(z_1^q,\ldots,z_k^q)$ is a product of the $z_i^q$ over a set $T$ of indices. For it
to contribute, $\Delta\widehat F_0$ must supply the exponent $qb_i-1$ of $z_i$, where
$b_i=i-1$ for $i\in T$ and $b_i=i$ otherwise. This exponent lies between $0$ and $kq-2$ only
if $1\le b_i\le k-1$. So the $k$ integers $b_i$ take at most $k-1$ values, two of the
exponents agree, and the coefficient vanishes by \eqref{alt}. For $k=1$ no value is
possible.

\casehead{The top monomial}
Let $F=(X_0\cdots X_k)^{q-1}$, so that $\widehat F=(e_1\cdots e_k)^{q-1}$. The requested
exponent of $z_k$ is $kq-1$, which is the degree of $\Delta\widehat F$ in $z_k$. Its
coefficient is obtained by taking $z_k^{k-1}$ from $\Delta$, with cofactor the Vandermonde
determinant in $z_1,\ldots,z_{k-1}$, and the term $z_ke_{i-1}(z_1,\ldots,z_{k-1})$ from each
$e_i$. What remains is the same expression in $k-1$ variables. By induction the coefficient
is one.

\casehead{Products of the $L_t$}
By \eqref{factor}, $\widehat F=\prod_ig(z_i)$ with $g(z)=\prod_{t\in\F_q}(z+t)^{m_t}$. Then
$\Delta\widehat F=\det\bigl(z_i^{j-1}g(z_i)\bigr)$, and the coefficient of
$\prod_iz_i^{qi-1}$ in this determinant is $\det\bigl([z^{qi-j}]g\bigr)$. Transposing gives
the formula.
\end{proof}

\subsection{The product of the evaluation forms}
By \eqref{factor} and $\prod_{t\in\F_q}(z+t)=z^q-z$,
\begin{equation}\label{hatP}
                    \widehat P_r=\prod_{i=1}^k(z_i^q-z_i)^r .
\end{equation}
Recall that $w=q-r-1$.

\begin{lemma}[The lowest contributing degree]\label{low}
Let $k\in\{r,r+1\}$, and let $R$ be a form of degree $D-rq$. Only the terms of
$\widehat R$ of total degree at least $kw$ contribute to $\tau(P_rR)$. If $\widehat R$ has
total degree at most $kw$, then
\begin{equation}\label{window}
 \tau(P_rR)=C_r\Bigl[\,\prod_{i=1}^k z_i^{w+i-1}\Bigr]\Delta\widehat R .
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{extract}, $\tau(P_rR)$ is the coefficient of $\prod_iz_i^{qi-1}$ in
$\Delta\widehat R\,\widehat P_r$. Expand each factor of \eqref{hatP} as
\[
     (z_i^q-z_i)^r=\sum_{b=0}^r(-1)^{r-b}\binom rb z_i^{qb+r-b} .
\]
If the term $b=b_i$ is taken in the $i$th factor, then $\Delta\widehat R$ must supply the
exponent
\[
                     q(i-b_i)-1-r+b_i
\]
of $z_i$. For $b_i\ge i$ this is negative. For $b_i\le i-1$ it decreases with $b_i$, and
its least value, at $b_i=i-1$, is $q-1-r+i-1=w+i-1$. The choice $b_i=i-1$ is available since
$i\le k\le r+1$. Hence a contributing monomial of $\Delta\widehat R$ has total degree at
least $kw+\binom k2$, with equality only for $b_i=i-1$ for all $i$. As $\Delta$ is
homogeneous of degree $\binom k2$, this proves the first assertion.

If $\widehat R$ has total degree at most $kw$, only the choice $b_i=i-1$ contributes. Its
coefficient is
\[
      \prod_{i=1}^k(-1)^{r-i+1}\binom r{i-1}=C_r .
\]
For $k=r$ this is the definition of $C_r$, because $\binom rr=1$ and
$\sum_{i=1}^r(r-i+1)=r(r+1)/2$. For $k=r+1$ the additional factor, for $i=r+1$, is one.
\end{proof}

\begin{prop}[Collapse]\label{collapse}
Let $1\le r<q$. In $B_{q,r}$, that is, for $k=r$,
\begin{equation}\label{collapseeq}
                     P_r=C_r\,X_0^r(X_1\cdots X_r)^{q-1}.
\end{equation}
Equivalently, $\tau(P_rR)=C_r\,[X_0^w]R$ for every form $R$ of degree $w$.
\end{prop}
\begin{proof}
Here $D-rq=w$. Let $R$ be a form of degree $w$. A monomial $X^\gamma$ of $R$ goes to
$\prod_je_{r-j}^{\gamma_j}$, of total degree $\sum_j(r-j)\gamma_j\le rw$, with equality only
for $X^\gamma=X_0^w$. Hence $\widehat R$ has total degree at most $rw$, and its part of
degree $rw$ is $[X_0^w]R\cdot(z_1\cdots z_r)^w$. By \eqref{window}, in which only this part
matters,
\[
   \tau(P_rR)=C_r\,[X_0^w]R\cdot\Bigl[\,\prod_iz_i^{i-1}\Bigr]\Delta=C_r\,[X_0^w]R .
\]
The form $C_rX_0^r(X_1\cdots X_r)^{q-1}$ has the same pairing with every $R$ of degree $w$.
The pairing is perfect, so \eqref{collapseeq} holds. This argument does not use
\eqref{row}. If \eqref{row} fails, both sides are zero.
\end{proof}

\begin{prop}[Injectivity]\label{inject}
Assume \eqref{row}, and let $k\ge r+1$. In $B_{q,k}$ multiplication by $P_r$ is injective
on the forms of degree at most $w$, and the same holds for $P_r X_k^r$.
Both maps have a nonzero kernel in degree $w+1$.
\end{prop}
\begin{proof}
Since $L_0=X_0$, the form $X_0^{q-r}$ of degree $w+1$ is nonzero and annihilates $P_r$. This
proves the last assertion.

\casehead{The case $k=r+1$}
Let $H'$ be a nonzero form of degree $e'\le w$ and put $H=X_k^rH'$,
$e=e'+r\le q-1$. We construct a form $G$ of degree $D-rq-e$ with
$\tau(P_rHG)\ne0$. Since $\widehat H=\widehat{H'}$, its individual
degrees are at most $e'$.
Let $A$ be the part of $\widehat H$ of highest total degree, say $\ell$.
It is symmetric and nonzero, by Lemma~\ref{subst}. Choose a monomial $z^\beta$ with nonzero
coefficient in $\Delta A$. The entries of $\beta$ are distinct by \eqref{alt}, and they lie
between $0$ and $(k-1)+e'\le k-1+w=q-1$. Moreover $\sum_i\beta_i=\ell+\binom k2$. Put
\[
       N=\det\bigl(z_i^{q-1-\beta_j}\bigr)_{i,j=1}^k,\qquad
       B=\frac{N}{\det(z_i^{k-j})_{i,j=1}^k}.
\]
The numerator vanishes whenever two variables coincide, so it is divisible
by the Vandermonde determinant. The quotient is symmetric, also in
characteristic two. Its degree in
each variable is at most $(q-1)-(k-1)=w$, and its total degree is
$k(q-1)-\ell-2\binom k2=kw-\ell$. By Lemma~\ref{subst} there is a form $G$ of degree
$D-rq-e=w+q-1-e\ge w$ with $\widehat G=B$. Then $\widehat{HG}=\widehat HB$ has total degree
at most $kw$, and its part of degree $kw$ is $AB$. By \eqref{window},
\[
 \tau(P_rHG)=C_r\Bigl[\,\prod_i z_i^{w+i-1}\Bigr]\Delta AB .
\]
We claim that the coefficient on the right equals $[z^\beta]\Delta A$. Since
$\det(z_i^{k-j})=(-1)^{\binom k2}\Delta$, we have $\Delta B=(-1)^{\binom k2}N$. Expanding
$N$ over permutations $\sigma$, and using $w+i-1-(q-1)=i-k$, we get
\[
 \Bigl[\,\prod_i z_i^{w+i-1}\Bigr]NA
    =\sum_\sigma\operatorname{sgn}(\sigma)\,\bigl[z^{(\beta_{\sigma(i)}+i-k)_i}\bigr]A
    =\sum_\sigma\operatorname{sgn}(\sigma)\,\bigl[z^{(\beta_j+\sigma^{-1}(j)-k)_j}\bigr]A ,
\]
where the second equality permutes the variables of the symmetric polynomial $A$. Put
$\pi(j)=k+1-\sigma^{-1}(j)$. Then $\operatorname{sgn}(\pi)=(-1)^{\binom k2}\operatorname{sgn}(\sigma)$, and
the exponent is $(\beta_j-\pi(j)+1)_j$. The sum is therefore
$(-1)^{\binom k2}[z^\beta]\Delta A$, and the two signs cancel. Thus
$\tau(P_rHG)=C_r[z^\beta]\Delta A\ne0$. Hence $P_rX_k^rH'\ne0$, which
also implies $P_rH'\ne0$.

\casehead{More variables}
Let $k_0=r+1$ and $k>k_0$.
Write
$B_{q,k}=B_{q,k_0}\otimes B'$, where $B'$ is the truncated ring in the added variables
$X_{k_0+1},\ldots,X_k$, and grade it by the degree in the added variables. Each $L_t$ is the
sum of the corresponding form in $X_0,\ldots,X_{k_0}$ and of a form in the added variables.
Hence $P_r$ equals the product $P_r^0$ formed in $B_{q,k_0}$ plus terms of positive degree
in the added variables. Let $H\ne0$ have degree at most $w$, and let
$H_0=\sum_\gamma H_\gamma X^\gamma$ be its part of least degree in the added variables, with
$H_\gamma\in B_{q,k_0}$ and $X^\gamma$ distinct basis monomials of $B'$. The part of $P_rH$
of the same degree is $\sum_\gamma(P_r^0H_\gamma)X^\gamma$. Some $H_\gamma$ is nonzero, of
degree at most $w$, and $P_r^0H_\gamma\ne0$ by the case just proved. Multiplication by $X_k^r$
also preserves this nonzero component, since all the added-variable
exponents there are at most $w$ and $w+r=q-1$. Hence $P_r X_k^rH\ne0$,
which also implies $P_rH\ne0$.
\end{proof}

\section{Counting and prescribing values}\label{counts}
\subsection{Nonzero values on a grid}
For $n\ge1$ and $0\le L\le n(q-1)$ define
\[
    \mu_q(n,L)=\min\Bigl\{\prod_{i=1}^n(q-\beta_i):
                \beta_i\in\Z,\ 0\le\beta_i<q,\ \sum_i\beta_i\le L\Bigr\}.
\]
Write $L=a(q-1)+b$ with $0\le b<q-1$. Then
\begin{equation}\label{muvalue}
      \mu_q(n,L)=(q-b)\,q^{\,n-a-1}\quad(a<n),\qquad \mu_q(n,n(q-1))=1 .
\end{equation}
Indeed the product decreases when an entry of $\beta$ is raised, and also when a unit is
moved from an entry $y\ge1$ to an entry $x\ge y$ with $x<q-1$, since
$(q-x-1)(q-y+1)<(q-x)(q-y)$. At the minimum at most one entry lies strictly between $0$ and
$q-1$. In particular $\mu_q(n,L)$ decreases with $L$.

\begin{lemma}[Counting on a grid]\label{grid}
Let $f$ be a polynomial in $n$ variables over $\F_q$ of degree at most $L\le n(q-1)$ whose
part of degree $L$ is nonzero modulo the $q$th powers of the variables. Then $f$ is nonzero
on at least $\mu_q(n,L)$ points of $\F_q^n$.
\end{lemma}
\begin{proof}
Replace $X_i^q$ by $X_i$ in $f$ until every exponent is below $q$. This does not change the
values of $f$. Each replacement lowers the total degree, so the monomials of degree $L$ with
all exponents below $q$ are not affected. Hence the reduced polynomial $\ol f$ is nonzero, of
degree $L$. Let $X^\beta$ be its leading monomial in the lexicographic order. We show by
induction on $n$ that $\ol f$ is nonzero on at least $\prod_i(q-\beta_i)$ points. Write
$\ol f=\sum_jc_j(X_2,\ldots,X_n)X_1^j$. Then $\beta_1$ is the degree of $\ol f$ in $X_1$,
and $(\beta_2,\ldots,\beta_n)$ is the leading exponent of $c_{\beta_1}$. By induction
$c_{\beta_1}$ is nonzero on at least $\prod_{i\ge2}(q-\beta_i)$ points, and at each of them $\ol f$ is
a nonzero polynomial of degree $\beta_1<q$ in $X_1$, with at least $q-\beta_1$ nonzero
values. Since $\sum_i\beta_i\le L$, the lemma follows from the definition of $\mu_q$. This is the equal-size case of the
Alon--F\"uredi grid bound \cite{AF,Grid}.
\end{proof}

\subsection{Proof of Theorem~A(i) and (ii)}
For the finite lists put
\[
 E(X)=\prod_{t\in\F_q}\prod_{a\in D_t}(L_t(X)-a),\qquad
 L=\sum_{t\in\F_q}|D_t| .
\]
Its support on the grid is $\U_k$, and its highest homogeneous part divides
$P_r$. With a list at infinity include also the factors $X_k-a$,
$a\in D_\infty$. The highest part then divides $X_k^rP_r$.

For a polynomial $G$ of degree $d'\le d$ let $H$ be its highest part.
When $k=r$ and $[X_0^{d'}]H=c\ne0$, Proposition~\ref{collapse} gives
\[
        P_rH=cC_r X_0^{r+d'}(X_1\cdots X_r)^{q-1}\ne0
        \quad\text{in }B_{q,r}.
\]
Indeed all other terms of $H$ contain a variable already raised to $q-1$.
Each extra point contributes a factor $L_t-a$ with coefficient one at $X_0$.
When $k\ge r+1$, Proposition~\ref{inject} gives $X_k^rP_rH\ne0$ for every
nonzero $H$ of degree at most $w$. In both cases the actual highest part
of $EG$ survives, since a multiple survives. By Lemma~\ref{grid},
\begin{equation}\label{actual}
 |\{x\in\U_k:G(x)\ne0\}|\ \ge\ \mu_q(k+1,L+d')
 \ \ge\ \mu_q(k+1,rq+d)=(q-r-d)q^{k-r}.
\end{equation}
With the list at infinity and $k\ge r+1$ the lower bound becomes
$\mu_q(k+1,L+|D_\infty|+d')$, which is positive. This proves both assertions.
\qed

\subsection{From graded ranks to counts}\label{ranks}
The grid bound uses a single surviving monomial. To count more points we
use the dimension of the whole image of multiplication. The following
estimate will also apply after additional exclusions.

\begin{prop}[Ranks in all degrees]\label{plateau}
Assume \eqref{row} and let $k=r+1$. Let $H$ be a nonzero form of degree $d\le w$,
and put $t=w-d$. For $0\le i\le q-1+t$, set $j=q-1+t-i$. In $B_{q,k}$,
multiplication by $P_rH$ on the degree-$i$ component has rank at least
\[
                    \binom{k+\min\{i,t,j\}}{k}.
\]
\end{prop}
\begin{proof}
The perfect pairing identifies this rank with the rank of the bilinear form
$(U,V)\mapsto\tau(P_rHUV)$ in degrees $i,j$, since $D-rq-d=q-1+t$.
When $i\le t$, Proposition~\ref{inject} gives injectivity on the products $HU$,
as $d+i\le w$. The same argument applies by symmetry when $j\le t$.
Suppose now that $i,j\ge t$, so both are at most $q-1$.

\casehead{Passing to the highest degree after substitution}
Write $h$ for the highest total-degree part of $\widehat H$, of degree $\ell$.
Let $\mathcal S_a$ be the space of symmetric polynomials of individual degrees at
most $a$ in $z_1,\ldots,z_k$. Under Lemma~\ref{subst} the two spaces become
$\mathcal S_i,\mathcal S_j$. We claim that the original rank is at least that of
\begin{equation}\label{leadingpair}
 (u,v)\longmapsto
 \Bigl[\,\prod_{a=1}^k z_a^{w+a-1}\Bigr]\Delta h u v
 \qquad (u\in\mathcal S_i,\ v\in\mathcal S_j).
\end{equation}
Use bases homogeneous in total $z$-degree. Multiply the original entry in degrees
$a,b$ by $T^{a+b+\ell-kw}$. Over $\F_q(T)$ this rescales rows and columns.
Entries with negative exponent were zero by Lemma~\ref{low}, so the matrix has
polynomial entries. At $T=0$, formula~\eqref{window} gives precisely $C_r$ times
\eqref{leadingpair}. Specialization cannot increase rank, and $C_r\ne0$.

\casehead{A univariate coefficient as a sum of values}
Set $n=k+t=q-d$. Work over an algebraic closure of a rational
function field over $\F_q$, and take $R(z)$ of degree $r$ with algebraically
independent coefficients. Extending scalars preserves rank. The polynomial
$z^qR(z)+1$ is separable, as one sees by specializing $R$ to $z^r$ if $p\nmid r$
and to $z^r+z$ otherwise. Choose any $n$ of its roots, forming a set $E$.
Every $k$ distinct members of $E$ are algebraically independent over $\F_q$.
Indeed, the equations $R(\alpha)=-\alpha^{-q}$ at these $k$ roots recover all
$k$ coefficients of $R$ by Vandermonde inversion. The roots therefore have
transcendence degree $k$. In particular $h$ is nonzero on every such tuple.

Put $C(z)=\prod_{\alpha\in E}(z-\alpha)$ and factor
\[
        A(z)B(z)=\frac{z^q R(z)+1}{C(z)},\qquad
        \deg A=i-t,\qquad \deg B=j-t .
\]
The degrees add up to $q+r-n=d+r$. For $\deg f\le 2q-d-2=n+q-2$, we have
\begin{equation}\label{univweights}
 [z^{q-1}]ABf=\sum_{\alpha\in E}\lambda_\alpha f(\alpha),
 \qquad \lambda_\alpha=-\frac{\alpha^{-q}}{C'(\alpha)}\ne0 .
\end{equation}
Indeed, division by $C$ gives a quotient of degree at most $q-2$, whose
contribution vanishes since $ABC=z^q R+1$. Interpolate the remainder at $E$,
using
\[
  [z^{q-1}]\frac{z^qR(z)+1}{z-\alpha}
       =R(\alpha)=-\alpha^{-q}.
\]
The first equality follows by expanding $1/(z-\alpha)$ at infinity.

\casehead{Diagonalization}
In \eqref{leadingpair} restrict to
$u=M\prod_a A(z_a)$ and $v=N\prod_a B(z_a)$, with $M,N\in\mathcal S_t$.
Multiply by $\prod_a z_a^{k-a}$ to extract exponent $q-1$ in every variable.
The individual degrees in $(\prod_a z_a^{k-a})\Delta hMN$ are at most
$2(k-1)+d+2t=2q-d-2$, so \eqref{univweights} applies in every variable.
Repeated roots give zero by the Vandermonde factor. Grouping the remaining
tuples by their underlying $k$-subsets $S\subseteq E$ yields
\[
 (-1)^{\binom k2}\sum_{|S|=k}
 \Delta(S)^2 h(S) M(S)N(S)\prod_{\alpha\in S}\lambda_\alpha .
\]
Here one may order each $S$ arbitrarily. Summing the signed products
$\prod_a z_a^{k-a}$ over its orderings gives the reversed Vandermonde
determinant, so this calculation requires no division by $k!$.

Evaluation on the $k$-subsets is an isomorphism on $\mathcal S_t$.
Indeed, if $M$ vanishes there, $\Delta M$ vanishes on all of $E^k$ and has
individual degrees at most $k-1+t=n-1$. Thus $\Delta M=0$ by interpolation,
and the dimensions agree by Lemma~\ref{subst}. All diagonal weights are
nonzero, so the restricted pairing has rank $\binom nk$, as required.
\end{proof}

\begin{theorem}[Support after a polynomial exclusion]\label{support}
Assume \eqref{row} and $k\ge r+1$. For $0\le d\le w$ set
\[
 N_d=2\binom{q+1-d}{r+2}+(r+d-1)\binom{q-d}{r+1}.
\]
Every nonzero polynomial $G$ of degree at most $d$ is nonzero on
at least $q^{k-r-1}N_d$ points of $\U_k$.
\end{theorem}
\begin{proof}
We may enlarge all finite lists to size $r$. First let $k=r+1$ and
$\deg G=d$. Let $H$ be the highest part of $G$. In the algebra of functions
on $\F_q^{k+1}$ the rank of multiplication by $EG$ equals the size of its
support, as is seen in the basis of point indicators. This rank is at least
the sum of the graded ranks of multiplication by $P_rH$ in $B_{q,k}$.
Indeed, choose homogeneous inputs in each degree whose images form a basis
of the image in that degree. Multiply the same inputs by $EG$ and reduce by
$X_i^q=X_i$. The highest parts of the resulting polynomials are the chosen
images in the truncated ring, because every reduction lowers degree.
A relation among the reduced polynomials would therefore give a relation
in the highest degree present.

Put $t=w-d$. Summing Proposition~\ref{plateau} gives the lower bound
\[
 2\sum_{i=0}^{t-1}\binom{k+i}{k}+(q-t)\binom{k+t}{k}
   =2\binom{k+t+1}{k+1}+(q-t-2)\binom{k+t}{k}=N_d .
\]
This includes $t=0$, when the sum is empty. The estimate implies the
affine bound of Theorem~A(ii). Indeed, $\binom{k+i}{k}\ge i+1$, and
summing $1+\min\{i,t,q-1+t-i\}$ for $0\le i\le q-1+t$ gives $q(t+1)$.

For the passage to higher degrees, $N_d/(q-d)$ is nonincreasing in $d$.
To see this, put $n=q-d$ and write
\[
 \frac{N_d}{n}=\frac1k\binom{n-1}{k-1}
       \left(\frac{2(n+1)}{k+1}+r+d-1\right).
\]
As $d$ increases by one, the binomial factor is multiplied by
$(n-k)/(n-1)$ and the parenthesis increases by $(k-1)/(k+1)$.
Its ratio to its previous value is at most $1+(k-1)/(2(n+1))$.
The product of the two ratios is at most one. Here $k=r+1$ throughout
this calculation. In particular the conclusion so far holds for $\deg G\le d$.

Now let $k=r+1+s$ with $s\ge1$. Regard $G$ as a polynomial in the first
$r+2$ variables with coefficients in the last $s$, and let $e$ be its degree
in the first block. Some coefficient of degree-$e$ terms is nonzero and has
degree at most $d-e$ in the last block. By Lemma~\ref{grid} it is nonzero
for at least $(q-d+e)q^{s-1}$ choices of that block. Each choice translates
the lists and leaves a test of degree $e$ on the first block. It contributes
at least $N_e$ points. Since
\[
 \frac{N_d}{N_e}\le\frac{q-d}{q-e}\le\frac{q-d+e}{q},
\]
the claimed bound follows.
\end{proof}

\begin{proof}[Proof of Theorem~A(iii) and the equality example]
Take $G=1$ in Theorem~\ref{support}. For $r=1$ and $k=2$ let
$D_t=\{t^3\}$. A polynomial of degree at most two agrees with $t^3$ at
no more than three inputs. Any $j\le3$ distinct agreements impose $j$ independent
conditions. Inclusion--exclusion therefore gives
\[
      |\U_2|=q^3-q\cdot q^2+\binom q2 q-\binom q3
             =2\binom{q+1}3 ,
\]
which is \eqref{strongcount}.
\end{proof}

\subsection{Prescribing values and derivatives}
At the endpoint of the next result one vanishing factor of the modulus
saves a full degree. We use the convention $\deg 0=-\infty$.
\begin{theorem}[Prescribed remainders]\label{jets}
Assume \eqref{row} and $k\ge r$. Let $M$ be monic of degree $s\le k-r+1$,
and let $\deg f<s$. Suppose $f(t)\notin D_t$ at every root of $M$ in
$\F_q$. If $s=k-r+1$, assume there is at least one such root. Then at least
\[
       \mu_q\left(k-s+1,\ \sum_{M(t)\ne0}|D_t|\right)
\]
members of $\U_k$ satisfy $h_x\equiv f\pmod M$.
\end{theorem}
\begin{proof}
Write $h_x=f+Mg$ with $\deg g\le k-s$. Off the roots the forbidden sets for
$g$ are $(D_t-f(t))/M(t)$. At the roots impose no restrictions.
If $k-s\ge r$, apply \eqref{actual} with $G=1$.

Suppose $k-s=r-1$. By translating the parameter we may assume a root is
zero. The highest part of the exclusion polynomial for $g$ divides
$\prod_{t\ne0}(\sum_{i=0}^{r-1}t^iY_i)^r$. This latter product has top
coefficient $(-1)^r C_r$. Indeed, take the coefficient of
$X_0^r(X_1\cdots X_r)^{q-1}$ in Proposition~\ref{collapse}. The factor
$L_0^r$ supplies the entire power of $X_0$. Setting $X_0=0$ in the
remaining factors extracts the scalar $(\prod_{t\ne0}t)^r=(-1)^r$ and
leaves the displayed product with $Y_i=X_{i+1}$. Thus its top coefficient
is nonzero. Lemma~\ref{grid} now gives the result.
\end{proof}

Taking $M=\prod_i(T-t_i)^{s_i}$ prescribes the coefficients of
$(T-t_i)^j$ for $0\le j<s_i$ in the expansion of $h_x$ at each $t_i$.
These are the Hasse derivatives, so the conclusion is valid in every
characteristic satisfying \eqref{row}. In particular, for distinct inputs
and all $s_i=1$, summing over the allowed values gives
\[
 |\U_k|\ge (q-r)^s\mu_q(k-s+1,r(q-s))
 \qquad (1\le s\le\min\{q,k-r+1\}).
\]
If $k\ge q-1$, one can instead evaluate at all $q$ inputs directly.
Surjectivity of evaluation gives the exact count
$q^{k+1-q}\prod_t(q-|D_t|)$.

\subsection{Two forbidden values in arbitrary characteristic}\label{quadratics}
The condition \eqref{row} is a sufficient condition for our full conclusion.
The next example separates existence from the prescription of a value.
\begin{prop}\label{quad}
For $q\ge3$, every system of lists of size at most two admits an avoiding
polynomial of degree at most two if and only if $q\ne4$.
For $q\ge5$ there are at least $\lceil q(q-4)/3\rceil$ such polynomials.
An arbitrary allowed value at one input can always be prescribed if and
only if $q$ is odd.
\end{prop}
\begin{proof}
For $q=3$ use interpolation. For $q\ge5$ we give the quantitative form of
the argument in \cite[Problem N6, Solution 4]{IMO}. Enlarge the lists to
size two, choose a uniformly random coefficient vector in $\F_q^3$, and let
$T$ count the hits. Evaluations at any three distinct inputs are independent
and uniform. With $(u)_j=u(u-1)\cdots(u-j+1)$ this gives
$\mathbb E (T)_j=(q)_j(2/q)^j$ for $1\le j\le3$. Hence
\[
 \mathbb E[(T-1)(T-3)(T-4)]
    =\mathbb E[(T)_3-5(T)_2+12T-12]=-\frac4q+\frac{16}{q^2}.
\]
The cubic is nonnegative at positive integers and equals $-12$ at zero.
Thus $\Pr(T=0)\ge(q-4)/(3q^2)$, proving the count.

For $q=4$, take the allowed sets to be the additive subgroup $\F_2$
at three inputs and its other coset at the fourth. Any allowed values have
nonzero sum, whereas the sum of a polynomial of degree at most two over
$\F_4$ is zero.

Theorem~A(i) gives the prescription for odd $q$. For even $q\ge4$ allow
zero at zero, prescribe $h(0)=0$ and forbid $0,t^3$ at all $t\ne0$.
Write $h(t)=t(a+bt)$. If $ab\ne0$ there is a nonzero root. If $a=0$
and $b\ne0$, then $h(b)=b^3$. If $b=0$ and $a\ne0$, choose $t$ with
$t^2=a$. The zero polynomial also fails.
\end{proof}

The coset obstruction extends to all $q$ with $q-r\le q/p$ and $k\le q-2$.
Choose $q-r$ allowed values in an additive hyperplane over $\F_p$ at every
input except one, and in a disjoint coset there. Their sum cannot vanish,
while $\sum_{t\in\F_q}h_x(t)=0$ in this degree range.

\subsection{An affine bound without the digit condition}
In higher dimension a result for general position gives the same
affine interpolation range in every characteristic.
\begin{cor}\label{large}
Let $k\ge2r$. For any $q$ linear forms in $k+1$ variables such that every
set of at most $k+1$ is independent, use their values in place of $h_x(t)$
in the definition of $\U_k$. The affine bound \eqref{actual} for
$k\ge r+1$ holds without \eqref{row}, including its interpolation
consequence on $\U_k$. The finite evaluation forms satisfy the independence hypothesis.
\end{cor}
\begin{proof}
For the evaluation forms use the Vandermonde determinant. For the affine assertion it suffices that multiplication by
$\prod_t L_t^r$ is injective through degree $w$. If $q\le k+1$ the forms are part of a system of coordinates, and multiplication by
a monomial with exponents $r$ is injective through degree $q-1-r$. Otherwise there are more
than $k+1$ forms, any $k+1$ of them are independent, and we apply
\cite[Corollary~8.2]{Graded} with rank $k+1\ge3$, total multiplicity $rq$ and largest
multiplicity $r$. Its hypothesis is
\[
           \bigl(\ceil{(k+1)/2}-1\bigr)q\ \ge\ rq-r ,
\]
which holds because $\ceil{(k+1)/2}\ge r+1$. It gives injectivity in every degree below
$q-r$.
\end{proof}

\subsection{Prescribing moments}
Let $1\le m<q$ and put $r=q-1-m$, so that $w=m$. Let $V$ be the matrix with $m$ rows and
with the $q$ columns $v_t=(1,t,\ldots,t^{m-1})^{\mathsf t}$, $t\in\F_q$. For a vector
$a=(a_t)$ the entries of $Va$ are the moments $\sum_tt^ja_t$, $0\le j<m$. We shall use the
following description of the kernel of $V$ here and in Section~\ref{deletion}.

\begin{lemma}\label{kernel}
The kernel of $V$ consists of the vectors $(h(t))_{t\in\F_q}$, where $h$ runs over the
polynomials of degree at most $r$, and distinct polynomials give distinct vectors.
\end{lemma}
\begin{proof}
For $0\le i\le q-2$ we have $\sum_{t\in\F_q}t^i=0$, including $i=0$. If $h$ has degree at
most $r$ and $j<m$, then $t^jh(t)$ has degree at most $q-2$, so that
$\sum_tt^jh(t)=0$. Thus these vectors lie in the kernel. They form a space of dimension
$r+1$, because a nonzero polynomial of degree less than $q$ is not identically zero on
$\F_q$. The kernel has dimension $q-m=r+1$, since $V$ has rank $m$.
\end{proof}

\begin{theorem}[Lists with a total deficit]\label{moments}
Assume \eqref{row} for $r=q-1-m$, allowing $r=0$. For sets $S_t\subseteq\F_q$,
$t\in\F_q$, let
\[
                  \delta=\sum_t\max(0,\ m+1-|S_t|),
\]
and suppose $\delta\le m$. Then for every $y\in\F_q^m$ the number of vectors
$a\in\prod_t S_t$ with $Va=y$ is at least
\[
                 \mu_q\Bigl(r+1,\sum_t(q-|S_t|)\Bigr)\ge m+1-\delta.
\]
\end{theorem}
\begin{proof}
Choose $a^0$ with $Va^0=y$. By Lemma~\ref{kernel} the solutions of $Va=y$ are the vectors
$a_t=a^0_t+h(t)$ with $\deg h\le r$, and $a_t\in S_t$ means that $h(t)$ avoids the
complement of $S_t-a^0_t$. This complement has $q-|S_t|=r+(m+1-|S_t|)$ elements. Put $r$ of
them, or all of them if there are fewer, into a list $D_t$, and treat the remaining ones as
further points. There are at most $\delta\le m=w$ further points in all. For $r\ge1$,
the top product of all these restrictions survives by the proof of
Theorem~A(i), with the extra exclusions included in $G$. Apply
Lemma~\ref{grid} using the actual total degree $\sum_t(q-|S_t|)\le rq+\delta$.
For $r=0$ the polynomials are the $q$ constants, and at most $\delta$
of them are excluded.
\end{proof}

For example, take four choices at each point of $\F_7$ and then remove any three of these
$28$ choices. One can still prescribe $\sum a_t$, $\sum ta_t$ and $\sum t^2a_t$ independently.
Before any removal every target has at least four representations, and the value $a_t$ at any
one point can be prescribed from its list.

\section{Duality and deletion}\label{deletion}
We begin over $\F_p$ with the functional $\tau_m$ from the introduction.
Section~\ref{sec:power-deletion} treats prime powers separately. The top coefficient of a product of columns can be computed by
summing a complementary monomial over the kernel. We state the identity for arbitrary
columns, because it also shows how list sizes enter.

\begin{lemma}[Duality]\label{duality}
Let $A$ be a matrix with $m$ rows and columns $u_1,\ldots,u_N$ over $\F_p$, let
$y\in\F_p^m$, and put
\[
              J_y(Z)=\prod_{j=1}^m\Bigl(1-\bigl((AZ)_j-y_j\bigr)^{p-1}\Bigr),
\]
a polynomial in $Z=(Z_1,\ldots,Z_N)$. Let $0\le a_i\le p-1$ with $\sum_ia_i=m(p-1)$, and
put $b_i=p-1-a_i$. Then
\begin{equation}\label{dual}
 \frac{\tau_m\bigl(\prod_i L_{u_i}^{a_i}\bigr)}{\prod_i a_i!}
      =[Z^a]J_y=(-1)^N\sum_{z\in\F_p^N,\ Az=y}z^b .
\end{equation}
If this coefficient is nonzero, then for all sets $S_i\subseteq\F_p$ with
$|S_i|\ge a_i+1$ the system $Az=y$ has a solution with $z_i\in S_i$ for every $i$.
\end{lemma}
\begin{proof}
The polynomial $J_y$ has degree at most $m(p-1)$, and its value at $z\in\F_p^N$ is one if $Az=y$
and zero otherwise.

\casehead{The first equality}
The monomial $Z^a$ has degree $m(p-1)$, so only the degree-$m(p-1)$ part
$(-1)^m\prod_j(AZ)_j^{p-1}$ of $J_y$ matters. Expand each factor by the multinomial theorem.
A term is given by a matrix $(c_{ji})$ of nonnegative integers with row sums $p-1$, and it
contributes to $Z^a$ if the column sums are the $a_i$. Its coefficient is
\[
     (-1)^m\prod_j\frac{(p-1)!}{\prod_ic_{ji}!}\prod_{j,i}A_{ji}^{c_{ji}} .
\]
The coefficient of $(X_0\cdots X_{m-1})^{p-1}$ in
$\prod_iL_{u_i}^{a_i}=\prod_i\bigl(\sum_jA_{ji}X_j\bigr)^{a_i}$ is the sum over the same
matrices of $\prod_i\bigl(a_i!/\prod_jc_{ji}!\bigr)\prod_{j,i}A_{ji}^{c_{ji}}$. The two
expressions differ by the factor $(-1)^m((p-1)!)^m/\prod_ia_i!=1/\prod_ia_i!$, by Wilson's
theorem.

\casehead{The second equality}
Sum $Z^bJ_y(Z)$ over $\F_p^N$. The result is $\sum_{Az=y}z^b$. On the other hand, the sum of
a monomial $Z^\gamma$ over $\F_p^N$ is $(-1)^N$ if every $\gamma_i$ is a positive multiple of
$p-1$, and zero otherwise. The polynomial $Z^bJ_y$ has degree at most
$\sum_ib_i+m(p-1)=N(p-1)$, so the only such monomial in it is $(Z_1\cdots Z_N)^{p-1}$. Its
coefficient is $[Z^a]J_y$.

\casehead{Lists}
Suppose that $[Z^a]J_y\ne0$. We may shrink the sets so that $|S_i|=a_i+1$. Reduce $J_y$
modulo the monic polynomials $\prod_{s\in S_i}(Z_i-s)$, of degree $a_i+1$ in $Z_i$. A
reduction step lowers the total degree, so it does not change the coefficient of $Z^a$,
which has the largest possible degree and needs no reduction itself. The reduced polynomial
has degree at most $a_i$ in each $Z_i$, it is nonzero, and it agrees with $J_y$ on
$\prod_iS_i$. A nonzero polynomial of these degrees does not vanish identically on
$\prod_iS_i$. A point where it is nonzero is a solution.
\end{proof}

\subsection{Proof of Theorem~B}
Put $r=p-1-m$ and $d_t=m-a_t$, so that $d_t\ge0$ and $\sum_td_t=m$. Apply
Lemma~\ref{duality} to the matrix $V$ of Section~\ref{counts}, with $q=p$, $N=p$, the
exponents $a_t$ and $y=0$. Here $b_t=p-1-a_t=r+d_t$. By Lemma~\ref{kernel} the kernel of $V$
is parametrized by the coefficient vectors $x\in\F_p^{r+1}$ of the polynomials $h_x$ of degree
at most $r$. Hence
\[
 \frac{\tau_m\bigl(\prod_tL_{v_t}^{a_t}\bigr)}{\prod_ta_t!}
    =(-1)^p\sum_{x\in\F_p^{r+1}}\prod_{t\in\F_p}h_x(t)^{r+d_t} .
\]
The summand is the value at $x$ of the form $F=P_r\prod_tL_t^{d_t}$ in the variables
$X_0,\ldots,X_r$ of Section~\ref{curve}, with $k=r$. Its degree is
$rp+m=(r+1)(p-1)$. As in the proof of Lemma~\ref{duality}, the sum of $F$ over $\F_p^{r+1}$
is $(-1)^{r+1}\tau(F)$. For $r\ge1$ the collapse \eqref{collapseeq} gives
\[
       F=C_r\,X_0^r(X_1\cdots X_r)^{p-1}\prod_tL_t^{d_t}=C_r\,(X_0\cdots X_r)^{p-1}
\]
in $B_{p,r}$, because the product of the $m$ further forms has coefficient one at $X_0^m$,
and $r+m=p-1$. For $r=0$ the form is $F=X_0^{p-1}$, and $C_0=1$. In both cases
$\tau(F)=C_r$. Altogether
\[
   \tau_m\Bigl(\prod_tL_{v_t}^{a_t}\Bigr)=(-1)^{p+r+1}C_r\prod_ta_t!
                    =(-1)^mC_{p-1-m}\prod_ta_t! ,
\]
since $p+r+1=2p-m$. Finally $C_r\not\equiv0$ modulo $p$ because $r<p$, and $a_t\le m<p$.
A labelled basis consists of one copy each of $m$ distinct columns, which can be chosen in
$\binom{p}{m}m^m$ ways. \qed

\begin{remark}\label{conic}
In dimension three, for $p\ge5$, the conclusion of Theorem~B extends to any $p$ columns of
which every three are independent, each repeated three times. By the theorem on planar arcs in \cite[Corollary~17.9.2]{Godsil} the $p$ directions lie on a smooth conic. A projective parametrization of the
conic that sends its remaining rational point to infinity identifies them with the columns
$v_t$, up to row operations and scalings of the columns. These operations multiply $\tau_3$
of a product of the right degree by a nonzero scalar, because the top degree of the truncated
ring is a line. They also preserve the conclusion of Theorem~\ref{moments} for these columns,
after the lists and the target are transformed.
\end{remark}

\subsection{Completing a deletion on the projective curve}
The extra list at infinity in Theorem~A has a deletion counterpart.
There are $m$ additional columns, so we need to delete $2m$ columns
in total to leave the top degree.
\begin{prop}\label{projdel}
For $1\le m<p$ take $m$ copies of each of the $p+1$ projective columns
$v_t$, including $v_\infty=(0,\ldots,0,1)^{\mathsf t}$. Delete any $m$
positions. From any $p$ parameters still represented one can delete
one more copy at each of $m$ distinct parameters and leave a nonzero
Alon--Tarsi coefficient.
\end{prop}
\begin{proof}
Put $k=p-m$, $r=k-1$. The kernel of the matrix of the $p+1$ different
parameters consists of the vectors $((h_x(t))_{t\in\F_p},x_k)$.
Indeed, the moments up to order $m-2$ vanish and the last finite moment
is $-x_k$, which cancels the contribution at infinity. The dimensions
agree. This calculation also applies to $m=1$, when only the last
moment occurs.

Let $b_t$ count the preliminary deletions and write $L_\infty=X_k$ in
the kernel coordinates. The product
\[
              F=P_r X_k^r\prod_{t\in\F_p\cup\{\infty\}} L_t^{b_t}
\]
is nonzero in $B_{p,k}$ by Proposition~\ref{inject}, since $w=m$.
When $r=0$, take $P_0=1$. Then $F$ is simply a nonzero form of
degree $m=p-1$.
Its degree is $(k+1)(p-1)-m$. Among the given $p=k+m$ parameters,
the products of $m$ distinct forms span degree $m$. Indeed, in a
linear relation, evaluate on a nonzero common zero of the complementary
$k$ forms to isolate each product, using the projective Vandermonde
property. The dimensions agree. Some such product has nonzero pairing
with $F$. If its parameters form $J$, the final multiplicities are
$a_t=m-b_t-\mathbf1_{t\in J}$. Their complementary exponents in
Lemma~\ref{duality} are $r+b_t+\mathbf1_{t\in J}$. Summing over the
kernel as in Theorem~B gives a nonzero coefficient.
\end{proof}

\subsection{The deletion coefficient over a prime power field}\label{sec:power-deletion}
Let $1\le m<q$ and take $m$ copies of every column
$v_t=(1,t,\ldots,t^{m-1})^{\mathsf t}$, $t\in\F_q$.
Write $d_t$ for the number of deleted copies of $v_t$, where $\sum_t d_t=m$.
Put
\[
 \tau_{m,q}(F)=\Bigl[(X_0\cdots X_{m-1})^{q-1}\Bigr]F,\qquad
 T_q(d)=\tau_{m,q}\Bigl(\prod_{t\in\F_q} L_{v_t}^{\,m-d_t}\Bigr).
\]
By the Vandermonde determinant the deleted columns form a basis precisely
when all $d_t\le1$. The following formula shows that the coefficient
depends only on the multiplicities of the deleted parameters.

\begin{theorem}[Deletion formula]\label{qdelete}
Define the positive rational number
\begin{equation}\label{eq:K-delete}
 K_m(d)=\prod_{j=0}^{m-1}\binom{m-1}{j}
       \prod_{t\in\F_q}\prod_{s=0}^{d_t-1}\frac{m}{m-s}.
\end{equation}
Then $K_m(d)$ is an integer and
\[
 T_q(d)=(-1)^{\binom m2} K_m(d)\quad\text{in }\F_q .
\]
In particular every deletion gives a nonzero coefficient when $m<p$.
For a basis deletion, $T_q(d)=C_{m-1}$, which is nonzero precisely
when $m=cp^b$ for some $1\le c<p$ and $b\ge0$.
\end{theorem}

\begin{proof}
For $m=1$ both $T_q(d)$ and $K_m(d)$ equal one. Suppose $m\ge2$ and put
\[
 Q(x)=\prod_t(x+t)^{d_t},\qquad
 g(x)=\frac{(x^q-x)^m}{Q(x)}=\prod_t(x+t)^{m-d_t}.
\]
By Lemma~\ref{extract} with $k=m-1$,
\[
 T_q(d)=\det D,\qquad
 D_{ij}=[x^{qj-i}]g(x)\quad(1\le i,j\le m).
\]
Indeed, the lemma gives the leading principal minor of order $m-1$, and
the last column is the last coordinate vector since $g$ is monic of
degree $m(q-1)$.

\smallskip\noindent\emph{A quotient ring of dimension $m$.}
In $R=\F_q[x]/(Q)$ let $y=x^q$. Since $(y-x)^m=0$, we may define
$B_1,\ldots,B_m\in R$ by
\[
 \sum_{j=1}^m B_j z^{j-1}
 =\frac{(z-x)^m}{z-y}
 =\sum_{a=1}^m\binom ma(-x)^{m-a}\sum_{j=1}^a y^{a-j}z^{j-1}.
\]
The second equality follows by subtracting $(y-x)^m$ from the numerator.
Let $\lambda$ extract the coefficient of $x^{m-1}$ from the representative
of degree less than $m$. For every polynomial $f$,
$\lambda(f)=[x^{-1}]f(x)/Q(x)$ in the Laurent expansion at infinity, by
division with remainder. Hence
\[
 \lambda(x^{i-1}B_j)
 = [x^{qj-i}]\frac{\sum_{a=j}^m\binom ma(-x)^{m-a}x^{qa}}{Q(x)}
 =D_{ij}.
\]
The omitted terms with $a<j$ have highest exponent $a(q-1)<qj-i$ after
division by $Q$. Let $B$ be the matrix whose $j$th column represents
$B_j$ in the ordered basis $1,x,\ldots,x^{m-1}$. Then
$D=(\lambda(x^{i+h-2}))_{i,h=1}^m B$. The first factor has ones on
the antidiagonal and zeros above it, so
\begin{equation}\label{eq:det-delete}
 T_q(d)=(-1)^{\binom m2}\det B .
\end{equation}

\smallskip\noindent\emph{Evaluation at the roots with multiplicities.}
For each distinct root $\alpha$ of $Q$ put $e_\alpha=d_{-\alpha}$.
The Chinese remainder theorem identifies $R$ with
$\prod_\alpha\F_q[w]/(w^{e_\alpha})$ by sending $x$ to $\alpha+w$
in the $\alpha$-component. Let $V$ be its matrix, with rows indexed by
$(\alpha,s)$, $0\le s<e_\alpha$, extracting $[w^s]$ in that component.
There $y=(\alpha+w)^q=\alpha$, since $e_\alpha<q$. Consequently, writing
each row as a polynomial in $z$ in ascending powers, $VB=W$, where
\[
 W_{\alpha,s}(z)=[w^s]\frac{(z-\alpha-w)^m}{z-\alpha}
      =(-1)^s\binom ms(z-\alpha)^{m-1-s}.
\]

To evaluate $\det W$, first regard the distinct $\alpha$ as indeterminates
over $\mathbb Q$. Let $A$ be the coefficient matrix of $(z-x)^{m-1}$,
with rows indexed by ascending powers of $x$ and columns by ascending
powers of $z$. It is antidiagonal, and the signs in its entries cancel
the reversal sign, giving $\det A=\prod_{j=0}^{m-1}\binom{m-1}{j}$.
The row $(\alpha,s)$ of $VA$ is
$(-1)^s\binom{m-1}{s}(z-\alpha)^{m-1-s}$.
Multiplying this row by $m/(m-s)$ gives the corresponding row of $W$.
Thus
\[
                  \det W=K_m(d)\det V .
\]
Both determinants are polynomials with integer coefficients in the
distinct formal roots. If a prime divided the
reduced denominator of $K_m(d)$, clearing denominators and reducing
modulo that prime would make $\det V$ identically zero. This is
impossible by the Chinese remainder theorem over a field of that
characteristic with sufficiently many distinct elements. Thus $K_m(d)$
is an integer. We may now specialize the identity to $\F_q$, where
$V$ is invertible. This gives $\det B=K_m(d)$, as required
by~\eqref{eq:det-delete}.

For $m<p$ every factor in~\eqref{eq:K-delete} is a unit modulo $p$.
For a basis deletion the second product is one, and the assertion follows
from the base-$p$ digit criterion for the binomial row of $m-1$.
\end{proof}

\begin{cor}[Classification of successful deletions]\label{cor:q-delete}
For $p\le m<q$, the coefficient $T_q(d)$ is nonzero precisely in the
following cases, where $1\le c<p$ and $b\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $m=cp^b$ and the deleted columns form a basis.
\item $m+1=cp^b$ and the integers $d_t$ add to $m$ without carries in base $p$.
\item $p$ is odd, $m=2p-2$, and exactly two parameters each lose $p-1$ copies.
\end{enumerate}
\end{cor}
\begin{proof}
Write $K_m(d)$ in factorials as
\[
 K_m(d)=\frac{(m!)^m}{\bigl(\prod_{j=0}^{m-1}j!\bigr)^2}
           \prod_t\frac{(m-d_t)!}{m!}.
\]
For each $L=p^i\le m$ with $i\ge1$, write $m=\ell L+b_L$ with $0\le b_L<L$.
By counting multiples of each $L$ in the factorials, the exponent of $p$
in $K_m(d)$ is the sum over $L$ of the integers
\begin{equation}\label{eq:leg-delete}
 B_L=\ell(L-b_L)-\sum_t\ceil{\frac{d_t-b_L}{L}} .
\end{equation}
Indeed, $\sum_{j=0}^{m-1}\floor{j/L}=L\binom{\ell}{2}+\ell b_L$.

Every $B_L$ is nonnegative. If $b_L=0$, it is
$m-\sum_t\ceil{d_t/L}$, zero exactly when all $d_t\le1$.
If $b_L=L-1$, it is $\floor{m/L}-\sum_t\floor{d_t/L}$, zero exactly
when adding the residues of the $d_t$ modulo $L$ gives a sum below $L$.
For $1\le b_L\le L-2$ we have
\[
 \sum_t\ceil{\frac{d_t-b_L}{L}}\le\frac{m}{b_L+1}\le\ell(L-b_L).
\]
For the first inequality, a positive summand $h$ requires
$d_t\ge b_L+1+(h-1)L\ge h(b_L+1)$.
The difference in the second inequality is
$b_L(\ell(L-b_L-1)-1)/(b_L+1)$. Equality throughout therefore forces
$\ell=1$, $b_L=L-2$, and two positive $d_t$, both equal to $L-1$.
These conditions also suffice.

Apply this analysis first with $L=p$. If $p\mid m$, only a basis
deletion can work, and Theorem~\ref{qdelete} gives \textup{(i)}.
If $m\equiv-1\pmod p$, every larger $L$ must have $b_L=L-1$ for $B_L$
to vanish, since $m=2L-2$ has the wrong residue modulo $p$.
This requires precisely $m+1=cp^b$, and vanishing for all $L$ is then
equivalent to the absence of carries. In the remaining case the equality
conditions at $L=p$ give \textup{(iii)}, and $m<p^2$ leaves no further
test.
\end{proof}

Over $\F_9$ these alternatives already give quite different outcomes.
For $m=3$ precisely the basis deletions work. For $m=4$ the only successful
pattern is $(2,2)$. For $m=5$ the pattern $(3,2)$ works and $(2,2,1)$
fails, since the latter addition produces a carry in base three.
For $m=7$ no deletion gives a nonzero coefficient.

\begin{cor}[Nonuniform lists]\label{nonuniform}
Let $1\le m<q$ and $\sum_t d_t=m$ with $d_t\ge0$. If $T_q(d)\ne0$,
lists with $|D_t|\le m-d_t$ admit at least
$\mu_q(m,\sum_t|D_t|)$ avoiding polynomials of degree at most $m-1$.
\end{cor}
\begin{proof}
The highest part of the exclusion product divides the product defining
$T_q(d)$. Apply Lemma~\ref{grid}.
\end{proof}

For example, let $p$ be odd and $q\ge p^2$. In degree at most $2p-3$
we can avoid $2p-2$ values everywhere except at two specified inputs,
where we can avoid $p-1$ values each. This is case (iii) of
Corollary~\ref{cor:q-delete}. The row condition for $2p-3$ fails.

The prime-field factorial identity \eqref{dual} does not directly extend
to exponent $q-1$ when $q>p$. Indeed, even the binary coloring conclusion
can fail over a proper extension. For a fixed nonzero $\F_p$-linear
functional on $\F_q^m$, each map $a\mapsto av$ followed by this functional
has a nonzero kernel element. Choose the two scalars at each column to
be zero and such an element. All colors then lie in the kernel of the
functional.

\subsection{Signed counts and their highest terms}\label{sec:signed}
It is useful to prove the degree calculation for an arbitrary list.
For a list $J$ of $f$ columns of height $m$ over $\F_p$ choose
two scalars $a_i^0,a_i^1$ with difference $c_i=a_i^1-a_i^0\ne0$ on
each occurrence. Allow a fixed translation $b\in\F_p^m$ and put
\[
 s(y)=\sum_{\varepsilon\in\{0,1\}^J}
 (-1)^{\sum_i\varepsilon_i}\,
 \mathbf1\!\left\{b+\sum_{i\in J}(a_i^0+c_i\varepsilon_i)u_i=y\right\}.
\]
Write $\mathbf1$ also for the all-ones vector in a multi-index.

\begin{lemma}[Highest term of a signed count]\label{signedtop}
Let $f=m(p-1)-j$ with $j\ge0$. The reduced polynomial of $s$ has
degree at most $j$. For $|\alpha|=j$ and $0\le\alpha_i<p$,
\begin{equation}\label{eq:signedtop}
 [y^\alpha]s(y)=
 \frac{(-1)^{f+j}\prod_{i\in J}c_i}{\prod_a\alpha_a!}
 [X^{(p-1)\mathbf1-\alpha}]P_J .
\end{equation}
In particular the degree is exactly $j$ if and only if $P_J$ survives
modulo the $p$th powers.
\end{lemma}
\begin{proof}
Expand the indicator as the product over rows of
$1-(b_a+\sum_i(a_i^0+c_i\varepsilon_i)u_{ai}-y_a)^{p-1}$.
After reduction by $\varepsilon_i^2=\varepsilon_i$, the alternating
sum keeps only the term containing all $f$ bits and multiplies its
coefficient by $(-1)^f$. This gives the degree bound, and every $y_a$
already has degree at most $p-1$. At degree $j$ in $y$ each bit was
used exactly once and no constant term was used. Choosing the slots
occupied by the $y_a$ and distributing the bits among the rest gives
the scalar
\[
   (-1)^{f+j+m}((p-1)!)^m\,\prod_{i\in J} c_i\Big/\prod_a\alpha_a!
\]
times the indicated coefficient of $P_J$. Wilson's theorem gives
\eqref{eq:signedtop}.
\end{proof}

\begin{proof}[Proof of Theorem~C]
The fixed coordinates contribute a translation. For $j=0$ the free
columns have nonzero top coefficient by Theorem~B, so the signed
count is a nonzero constant. For $j>0$ the free product divides the
product for a containing face of codimension $m$. It too survives,
and Lemma~\ref{signedtop} gives degree exactly $j$.
Apply Lemma~\ref{grid} and \eqref{muvalue}. When $j=1$ the signed
count is nonconstant affine, so exactly $p^{m-1}$ targets are zeros.
\end{proof}

\section{Representations from lists}\label{lists}
Let $A$ be a matrix of rank $m\ge1$ with $m$ rows and $N$ columns over a finite field. We
prescribe $Az=y$ and require each $z_i$ to lie in a given list. Two sources of flexibility
are available. If the columns of $A$ contain two disjoint bases, the injectivity theorem of
\cite{Graded} allows lists that omit a fixed number of values, together with further
conditions that involve several coordinates at once (Theorem~\ref{two}). If $A$ consists of
$p$ bases over $\F_p$ and one of them can be deleted successfully, Lemma~\ref{duality}
allows the coordinates of that basis to be fixed before the lists and the target are known
(Lemma~\ref{reserve}).

\subsection{Two disjoint bases}
For a polynomial function on the solution space $\mathcal S_y=\{z:Az=y\}$, the degree is
measured in affine coordinates on this space. It does not depend on their choice.

\begin{theorem}\label{two}
Let $A$ be a matrix over $\F_q$ whose columns contain two disjoint bases. Let $t\ge1$, and
at each coordinate forbid at most $t$ values. Assume that $q\ge7t$, or that $q=p$ is prime
and $2p\ge13t$, or that $(q,t)=(4,1)$, and put $D=q-3t-1$. Then for every target $y$ the
following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A polynomial of degree at most $D$ on $\mathcal S_y$ is determined by its values on
the allowed solutions. More precisely, a nonzero polynomial of degree $d\le D$ is nonzero on
at least $\mu_q(N-m,Nt+d)$ allowed solutions.
\item The number of allowed solutions is at least
\[
   \max\left\{\binom{N-m+D}{N-m},\
               (q-t)^{N-2m}\max\left\{\binom{m+D}{m},\mu_q(m,2mt)\right\}\right\}.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
\casehead{Two bases of coordinate forms}
After a permutation of the columns write $A=[B\ C\ E]$ with $B$ and $C$ invertible. The
solutions of $Az=y$ are
\[
                z=\bigl(x,\ C^{-1}(y-Bx-Eu),\ u\bigr),\qquad x\in\F_q^m,\ u\in\F_q^{N-2m},
\]
so that $(x,u)$ are affine coordinates on $\mathcal S_y$, and each coordinate $z_i$ is an
affine function of $(x,u)$. Consider the list of the $N$ linear parts. The first and third
blocks, $x$ and $u$, form a basis of the space of linear forms. The second block consists of
$m$ independent forms, because $C^{-1}B$ is invertible. Complete the second block to a
basis. The list of linear parts is then contained in a union $E'$ of two bases.

\casehead{Injectivity}
We claim that multiplication by the product of the $t$th powers of the $N$ linear parts is
injective through degree $D$ modulo $q$th powers. It suffices to prove this for the multiple
$P_{E'}^t$. In the first two ranges of $q$ this is \cite[Theorem~A]{Graded}. Let
$(q,t)=(4,1)$, so that $D=0$ and the claim is that $P_{E'}\ne0$ modulo fourth powers. In
the coordinates of the first basis write the two products as $X=\prod_ix_i$ and
$Y=\prod_i(Mx)_i$, with $M$ invertible. In characteristic two $Y\equiv(\det M)X$ modulo the
squares $x_i^2$, since the permanent equals the determinant. Squaring gives
$Y^2\equiv(\det M)^2X^2$ modulo fourth powers, so that $XY^2\equiv(\det M)^2X^3\ne0$. Hence
$XY\ne0$.

\casehead{Counting}
Enlarge the forbidden sets to size $t$, and let $F$ be the product of the $Nt$ affine
functions $z_i-c$ over the forbidden pairs. Its top part is the product just considered, and it
is nonzero exactly on the allowed solutions. Let $G\ne0$ have degree $d\le D$. By injectivity the
top part of $FG$ is nonzero modulo $q$th powers, and Lemma~\ref{grid}, in the $N-m$ variables
$(x,u)$, gives (i). The first bound in (ii) is the dimension of the space of polynomials of
degree at most $D$, on which evaluation is injective. For the second bound choose the
entries of $u$ freely among their allowed values, in at least $(q-t)^{N-2m}$ ways. For each
choice the linear parts of $x$ and $C^{-1}(y-Bx-Eu)$ form two bases in dimension $m$. The
argument above in this dimension gives both the dimension bound
$\binom{m+D}{m}$ and the grid bound $\mu_q(m,2mt)$ for the allowed values
of $x$.
\end{proof}

When $t=1$, two disjoint bases suffice for interpolation through degree $q-4$ for all
$q\ge4$ with $q\ne5$. With $A=[M\mid-I]$ and $M$ invertible, this recovers the statement about exclusions
on the coordinates of $x$ and of $Mx$ in the quantitative Alon--Jaeger--Tarsi theorem
\cite[Theorem~1.1]{Graded}. For $m\ge2$ the degree cannot be increased uniformly. In two
variables use four distinct factors of $Y\prod_{c\in\F_q}(X-cY)$ as the two bases. The
product of the remaining $q-3$ factors is a nonzero polynomial of degree $q-3$ that vanishes
at every point outside the four kernels. In higher dimension adjoin the same further
coordinates to both bases.

\subsection{A direct argument over extension fields}\label{frobenius}
Here we give a separate interpolation result for products of bases.
It allows different list sizes in different coordinates and works over
small nonprime fields. The test polynomials can have large total degree.

\begin{prop}[Individual degree bounds]\label{rectangle}
Let $1=h_0<h_1<\cdots<h_\ell=q$ be powers of $p$, and let
$M_1=I,M_2,\ldots,M_\ell$ be invertible matrices of order $n$ over $\F_q$.
In the first block $x$ forbid $a_i<h_1$ values in coordinate $i$.
For each $j\ge2$ forbid at most $h_j-h_{j-1}$ values in each coordinate
of $M_j x$. The allowed inputs determine every polynomial with
$\deg_{x_i}<h_1-a_i$ for all $i$. In particular there are at least
$\prod_i(h_1-a_i)$ allowed inputs.
\end{prop}
\begin{proof}
Write $X=\prod_i x_i$ and $Y_j=\prod_i(M_jx)_i$. For a power $u$ of $p$
and an invertible matrix $M$,
\[
        \prod_i(Mx)_i^{u-1}\equiv(\det M)^{u-1}X^{u-1}
                        \pmod{(x_1^u,\ldots,x_n^u)} .
\]
It suffices to check scalings, permutations and elementary row additions,
since linear changes preserve the ideal by Frobenius. For a row addition
every new term contains a factor $x_i^u$. Take $u=h_j/h_{j-1}$ and raise
to $h_{j-1}$. This identifies $Y_j^{h_j-h_{j-1}}$ with a nonzero scalar
times $X^{h_j-h_{j-1}}$ modulo the $h_j$th powers. Starting at $j=\ell$
and descending to $2$ gives
\[
        \prod_{j=2}^{\ell}Y_j^{h_j-h_{j-1}}
                 \equiv c X^{q-h_1}\pmod{(x_1^q,\ldots,x_n^q)},\qquad c\ne0.
\]
Indeed $X^{q-h_j}$ kills the error ideal at step $j$.

Pad the lists of forbidden values in blocks $j\ge2$ to their stated maxima.
For a nonzero test with highest part $H$, multiplication by the product of
the exclusion factors has highest part congruent to
$cH\prod_i x_i^{q-h_1+a_i}$. All its monomials survive. Apply
Lemma~\ref{grid} and then count the dimension of the test space.
\end{proof}

For two bases one may take $h_1=q/p$ when $q$ is not prime. With
$t<q/p$ exclusions per coordinate this gives at least $(q/p-t)^n$
allowed inputs. In characteristic two this includes all $t<q/2$.
For an affine solution space as in Theorem~\ref{two}, the same conclusion
holds in the first basis of coordinates used in its proof, with $n=N-m$.
Translate the forbidden sets to absorb constants and add unrestricted
coordinates to complete the second basis.

With one forbidden value in every coordinate, $q=p^a$ with $a\ge\ell$ and
$h_j=p^{a-\ell+j}$ for $j\ge1$, Proposition~\ref{rectangle} contains the theorem of
\cite{Several} that some $x$ makes $x,M_2x,\ldots,M_\ell x$ nowhere zero,
here with a count and an interpolation statement. The argument of
\cite{Several} also rests on the invariance of the ideals of $p^s$th powers
under linear changes of variables.

\subsection{A basis chosen before the lists}
Let $A$ now consist of $mp$ columns of height $m$ over $\F_p$, for instance of $p$ bases.
Call a basis $I$ among the columns a \emph{reserve} if the product of the remaining
$m(p-1)$ columns is an Alon--Tarsi basis, that is, if $\tau_m(P_{A\del I})\ne0$.

\begin{lemma}\label{reserve}
Let $I$ be a reserve. For every target $y$, arbitrary prescribed values $z_i$ for $i\in I$,
and arbitrary two-element lists for $i\notin I$, the system $Az=y$ has a solution with the
prescribed values and with $z_i$ in its list otherwise. In particular, with two-element
lists at all coordinates every target has at least $2^m$ representations.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{duality} with $a_i=0$ for $i\in I$ and $a_i=1$ otherwise. The coefficient
in \eqref{dual} is $\tau_m(P_{A\del I})\ne0$, and the lists may have one element on $I$ and
two elsewhere. The $2^m$ choices from the lists on $I$ give distinct solutions.
\end{proof}

The number $2^m$ cannot be improved. For $p$ copies of the coordinate basis and the lists
$\{0,1\}$, the target zero has exactly $2^m$ representations.

\subsection{Proof of Theorem~E}\label{sec:loss}
We give the proof for arbitrary rank loss. Suppose the rank after deletion
is $s\le m$ and set
\[
                        D'=qs-|A'|=D-q(m-s).
\]
Use coordinates on the span of $A'$. An invertible linear change of
variables preserves the ideal of $q$th powers by Frobenius. Thus a
product of forms in this span survives in the original truncated ring
if and only if it survives in the $s$-variable ring. For $s=0$ the
only surviving product is empty. The complement of the reserve has
no zero column, nor does the reserve, so in this case $A'$ is empty.

\casehead{The maximal product}
Let $I$ be the reserve and take $J_0=A'\del I$. Its product survives,
since it divides $P_{A\del I}$. Enlarge $J_0$ in $A'$ to an
inclusion-maximal sublist $J$ with surviving product. Then $F=A'\del J$
is a subset of $I$, hence independent. Write $|J|=(q-1)s-k$.
The degree bound gives $k\ge0$, and
\[
                         a:=|F|=s-D'+k .
\]
Take the forms indexed by $F$ as the first $a$ coordinates and complete
them to a coordinate system with forms indexed by $J$. Each of the
first $a$ coordinates annihilates $P_J$ by maximality. For every other
coordinate its $(q-1)$st power annihilates $P_J$, since the coordinate
itself occurs in the product. Consequently every surviving monomial
has exponent $q-1$ in the first $a$ coordinates and at least one in
each remaining coordinate. Thus
\[
         (q-1)s-k\ge(q-1)a+s-a=s+(q-2)(s-D'+k).
\]
In particular $D'\ge0$ (also $|A'|=|F|+|J|\le qs$), and
$(q-1)k\le(q-2)D'$. This proves the product assertion, with $m,D$
replaced by $s,D'$.

\casehead{Targets over a prime field}
Let $q=p$. Work in the coordinates just chosen. Fixed columns contribute
a translation. Lemma~\ref{signedtop} gives a signed count of degree $k$
whose top monomials use only the last $s-a$ target coordinates and have
each exponent at most $p-2$. In a graded monomial order let $y^\alpha$
lead this count. Its support has size at least $\prod_i(p-\alpha_i)$.
Indeed, multiply the count by the monomials $y^\nu$ with
$0\le\nu_i\le p-1-\alpha_i$ and reduce by $y_i^p=y_i$.
Each distinct leading term survives, since every reduction lowers degree.
The products are linearly independent functions supported on the same set.

For $p=2$ one has $k=0$. For $p>2$, write $k=h(p-2)+b$ with
$0\le b<p-2$. Moving a unit from a smaller positive exponent to a
larger one below $p-2$, as in \eqref{muvalue}, gives at least
\[
 \begin{cases}
   2^h (p-b)p^{s-h-1},&h<s,\\
   2^s,&h=s
 \end{cases}
\]
represented targets in the span. At $p=3$ this is $2^k3^{s-k}$.
This proves Theorem~E. \qed

Both estimates are sharp. Start with $q$ copies of each of $m$ basis
vectors. Leave just one copy in each of $h$ directions and retain every
copy in the others. Then $D=h(q-1)$ and every surviving product has
$k\ge h(q-2)$. At $q=p$ the $h$ single copies allow just two values
each, and the other directions supply all $p$ values once $p-1$ copies
are free in each. Over a proper extension the product assertion remains
valid, but the binary count faces the linear-functional obstruction
at the end of Section~\ref{sec:power-deletion}.

\subsection{A direct deletion argument in general position}\label{uniform}
For any list of $mp$ nonzero columns, once one reserve is known, a specified
occurrence can be included in a reserve. We recall the argument from
\cite[Section~10]{Strong} since we also use it for graphs.
\begin{lemma}[Single exchange]\label{single}
If a reserve exists, each specified nonzero column occurrence belongs to
some reserve.
\end{lemma}
\begin{proof}
Let $I$ be a reserve omitting the specified occurrence $u$, and let
$P=P_{A\del I}$. Write $L_u=\sum_{s\in I}c_sL_s$. Then
\[
  0\ne\tau_m(P)=\sum_{s\in I} c_s\,\tau_m((P/L_u)L_s).
\]
Any nonzero summand allows the exchange of $s$ for $u$ in $I$.
\end{proof}

For directions in general position we can delete one more column from a
list with one more occurrence, and prescribe two directions simultaneously.

\begin{theorem}[Prescribed directions]\label{uniformdel}
Let $\epsilon\in\{0,1\}$. Suppose a spanning list in $\F_p^m$ has
$mp+\epsilon$ nonzero columns, at most $p$ in each direction, and any $m$
distinct directions are independent. One can delete $m+\epsilon$ columns
in distinct directions, including any specified $1+\epsilon$ occurrences
in distinct directions, and leave a nonzero top coefficient.
\end{theorem}
\begin{proof}
Write $L_1,\ldots,L_s$ for representatives of the directions and $b_i$ for
their multiplicities. Column scalings are immaterial. Put $D=m(p-1)$
and $h=s-m$, so $h\ge\epsilon$. For any $a\ge0$, the products of $a$
distinct forms from $m+a-1$ forms in general position are a basis for
the forms of degree $a$. Indeed, to isolate one product in a relation,
evaluate on a nonzero common zero of the $m-1$ omitted forms. The number
of products equals the dimension. For $a=0$ use the empty product.

We claim that $P=\prod_i L_i^{b_i-1}$ is nonzero modulo $p$th powers.
Its degree is $D-h+\epsilon\le D$. Suppose it vanishes. More generally
let $Q$ be any vanishing product of these forms of degree at most
$D-h+1$ and at most $D$, with all exponents below $p$. Choose a factor
$L_i$ of positive exponent. For every $h$-subset $J$ of the other indices,
take a directional derivative in a direction killing all the $m-1$ forms
outside $J\cup\{i\}$ and nonzero on $L_i$. The ideal of $p$th powers is
stable under differentiation. After multiplication by $\prod_{j\in J} L_j$,
all derivative terms except the one at $i$ are multiples of $Q$. The
coefficient at $i$ is nonzero, so
\[
             (Q/L_i)\prod_{j\in J}L_j=0
             \quad\text{modulo }p\text{th powers}.
\]
These products of $h$ forms span degree $h$. Since $\deg(Q/L_i)\le D-h$,
the perfect pairing forces $Q/L_i=0$ in the quotient. Iteration would
give $1=0$, proving the claim.

The complementary degree for $P$ is $h-\epsilon$. Exclude the prescribed
$1+\epsilon$ directions from the $s$ available ones. The remaining
$m+(h-\epsilon)-1$ forms have squarefree products spanning that degree.
Some such product pairs nontrivially with $P$. Restore one occurrence of
each factor of this product and delete one in each other direction.
\end{proof}

Both restrictions have content. Over $\F_3$ the list $X,X,Y,Y,X+Y,X-Y$
has no successful deletion of the two prescribed directions $X,Y$,
since the complement is $XY(X^2-Y^2)$. For $\epsilon=2$ take four copies
of each of $X,Y,X+Y,X-Y$ over $\F_7$. Deleting four distinct directions
leaves $X^3Y^3(X^2-Y^2)^3$, whose coefficient at $X^6Y^6$ is zero.

\begin{prop}\label{criteria}
Let $A$ consist of $p$ bases of $\F_p^m$. A reserve exists under each of the following
hypotheses.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $p=2$, or $m\le3$, or $m=4$ and $p=3$.
\item Any $m$ distinct column directions are independent.
\item $m\le p+1$, and the arrangement has a lift over $\Z/p^2\Z$ in which the span of every
sublist is a direct summand of the same rank as over $\F_p$.
\end{enumerate}
\end{prop}
\begin{proof}
(i) For $p=2$ delete one of the two bases. The top coefficient of the product of the other
one is the permanent of its matrix, which equals the determinant modulo two. The other cases
are \cite[Theorem~A]{Strong}, which includes a computation in the ternary case.

(ii) A direction occurs at most once in each basis, so its multiplicity is
at most $p$. Apply Theorem~\ref{uniformdel} with $\epsilon=0$.

(iii) In rank one there is nothing to prove. In higher rank we apply
\cite[Theorem~3.1(a) and Proposition~B.1]{Strong}. Each subspace $F$
contains $b_F\le p\dim F$ columns since each basis contributes at most
$\dim F$. For every nonzero proper flat $F$, take the span of its lifted
columns. This is a direct summand of rank $\dim F\ge\ceil{b_F/p}$ reducing
to $F$. The summands on a chain form a flag. Lifting a basis adapted to
the reduced flag within these summands gives a common basis as required
in part~(a), also for $m=p+1$. These properties persist under extension
to the length-two Witt vectors of an algebraic closure of $\F_p$.
\end{proof}

\begin{cor}[Choosing smaller lists]\label{discount}
Let $M\in\mathrm{GL}_m(\F_p)$ and $0\le j\le p-2$. Suppose that the list consisting of
$j+1$ copies of each column of $M$ and $p-j-1$ copies of each column of $-I$ satisfies one
of the hypotheses of Proposition~\ref{criteria}. Then for arbitrary input lists of size
$j+2$ and output lists of size $p-j$ there is an $x$ such that every entry of $x$ and of
$Mx$ lies in its list. Moreover there are $m$ positions among the $2m$ entries of $(x,Mx)$,
corresponding to a basis among the columns of $[M\mid-I]$, at which the sizes of the lists
may be reduced by one. The positions can be chosen before the lists
are given, subject to including any one specified position.
\end{cor}
\begin{proof}
The expanded list $A$ in the statement consists of $p$ bases. Use Lemma~\ref{single}
to choose a reserve $I$ containing a copy of the specified position.
A basis contains at
most one copy of a given column, so $I$ corresponds to $m$ of the $2m$ columns of
$[M\mid-I]$. Apply Lemma~\ref{duality} to the matrix $[M\mid-I]$ and the target zero, with
exponents equal to the multiplicities that remain after the deletion of $I$. These are $j+1$
or $j$ at an input position and $p-j-1$ or $p-j-2$ at an output position.
They are at most
$p-1$, and their sum is $m(p-1)$. The coefficient in \eqref{dual} is
$\tau_m(P_{A\del I})$ divided by factorials, which is nonzero. A solution of $Mx-z=0$ with
entries in the lists is the required $x$.
\end{proof}

These are the list sizes in DeVos's matrix choosability conjecture \cite{Matrix,West}.
Hypothesis (ii) applies, for example, when every square minor of $M$ is nonzero. The
conclusion extends to block triangular matrices whose diagonal blocks are invertible and
satisfy the hypothesis. Solve the blocks in order, translating each successive output list
by the contribution that is already known. The reserved columns form a basis by block
triangularity.

\section{Orientations with a prescribed tree}\label{graphs}
Let $G$ be a connected loopless multigraph with vertices $v_0,\ldots,v_n$, where $v_0$ is
called the root. Fix a reference orientation. To an edge $e$ from $u$ to $v$ assign the
column $u_e$ with entry $1$ at $u$ and $-1$ at $v$, and delete the entry at the root. Thus
$L_{u_e}=X_u-X_v$ with $X_{v_0}=0$, and for a vector $z$ indexed by the edges the entries of
$Az$ are the net outflows at the vertices other than the root. A set of $n$ edges is a basis
of columns exactly when it is a spanning tree. We assume that $G$ has $pn$ edges, and we call
a spanning tree $T$ a reserve if its edges form a reserve in the sense of
Section~\ref{lists}.

\subsection{Removing a vertex}\label{smoothing}
Changing the reference orientation changes the complementary product only
by a sign. Changing the root amounts to an invertible change of variables
on vertex labels modulo constant labels. Such changes preserve nonvanishing
of the top coefficient. We may therefore choose the root separately at
each step. We use the following reduction, related to the deficit-two
argument in \cite[Section~10]{Strong}.

\begin{lemma}[Removing a vertex]\label{remove}
Suppose $G$ is a union of $p$ edge-disjoint spanning trees on at least two
vertices. Let $v$ have degree $p+t$. Assume either $0\le t\le2$, or
$v$ has at most two distinct neighbors. We can remove $v$ and add $t$
edges between its neighbors so that the resulting graph $G'$ is a union
of $p$ edge-disjoint spanning trees. If $G'$ has a reserve, so does $G$.
\end{lemma}
\begin{proof}
In both cases $t\le p$, since each tree uses at most one edge to each
neighbor in the second case. We first arrange that $t$ trees have degree
two at $v$ and all others have degree one. If some tree $A$ has degree
at least three at $v$, another tree $B$ has degree one there, say with the
edge $vy$. Choose a component $C$ of $A-v$ that does not contain $y$, and
let $vx$ be the edge of $A$ from $v$ to $C$. Since $v$ is a leaf of $B$,
the path from $x$ to $y$ in $B$ avoids $v$, and it leaves $C$ along an edge
$f$. Replace $A$ by $A-vx+f$ and $B$ by $B-f+vx$. Both are spanning trees,
because $f$ joins $C$ to the rest of $A-vx$, and $vx$ joins the two
components of $B-f$, which contain $x$ and $y$. The degree of $A$ at $v$
drops by one and that of $B$ becomes two, so the excess above degree two
decreases. Repeating gives the desired packing.
Remove $v$, replacing each two-edge path through $v$ by a new labelled
edge, called a virtual edge. This constructs $G'$.

Let $T'$ be a reserve of $G'$. When $t>0$, use Lemma~\ref{single} to
include a specified virtual edge in $T'$. If $T'$ contains all virtual
edges, removing them leaves $t+1$ components. Each has a neighbor of
$v$, since the removed edges joined these components into a tree (for
$t=0$ use any neighbor). Add one edge from $v$ to each component.
The resulting tree is a reserve. Indeed, with the root different from
$v$, there remain exactly $p-1$ factors involving $X_v$ in its complement.
Extracting $X_v^{p-1}$ gives the old complementary product up to sign.
This handles $t=0,1$.

Suppose $t=2$ and just one virtual edge $u$ belongs to $T'$. Write $w'$
for the other. The forest $T'-u$ has two components. Let $P$ be the
product of the original edges away from $v$ outside this forest.
For each of the $p+2$ edges at $v$ let $x_i$ be the variable of its
other endpoint, with the root variable zero, and put
$\beta_i=\tau_{n-1}(P x_i)$. If the indices $c,d$ define $w'$, then
$\beta_c-\beta_d=\tau_{n-1}(P(x_c-x_d))\ne0$, by the choice of $T'$. Partition the indices
according to the two components. Both parts are nonempty since $u$ joins
them. To lift the forest, choose an index $a$ from one part and $b$
from the other and add their two edges. Extracting $X_v^{p-1}$ from
$\prod_{i\ne a,b}(X_v-x_i)$ shows that the new coefficient is, up to sign,
\[
                         \sum_i\beta_i-\beta_a-\beta_b .
\]
If every choice fails, varying one index at a time shows that the
$\beta_i$ are constant on each part, with distinct constants $\alpha,\gamma$.
Now $w'$ also joins the parts. As the two virtual edges used disjoint
pairs of indices, the size $l$ of the first part satisfies $2\le l\le p$.
The vanishing equation becomes $(l-1)(\alpha-\gamma)=0$ in $\F_p$,
a contradiction.

It remains to consider $t>2$ with two neighbors $A,B$. Let their
multiplicities be $a,b\le p$, so $a+b=p+t$. All virtual edges join
$A$ to $B$ and $T'$ contains exactly one. Replace it by one edge to
each neighbor. With root $B$, the coefficient of $X_v^{p-1}$ in
$(X_v-X_A)^{a-1}X_v^{b-1}$ is
$(-1)^{t-1}\binom{a-1}{t-1}X_A^{t-1}$. Since $t\le a\le p$, this is a
nonzero multiple of the product of the $t-1$ unused virtual edges.
The lift is a reserve.
\end{proof}

\begin{cor}\label{elimination}
For every prime $p$, a union of $p$ edge-disjoint spanning trees admits
a reserve if its underlying simple graph has an elimination order in
which every vertex has at most two remaining neighbors when removed,
with its two neighbors joined whenever they are distinct.
\end{cor}
\begin{proof}
Apply Lemma~\ref{remove} in that order. The simple graph after each
reduction is a subgraph of the graph obtained by the specified removal
and addition. The one-vertex graph has the empty reserve, with coefficient one.
\end{proof}

\subsection{Proof of Theorem~D}
\casehead{Existence of the tree}
For a single vertex all three assertions are immediate. Assume $n\ge1$.
For $p=2$ either of the two trees is a reserve by the determinant identity
in characteristic two. For $p=3$, a union of three spanning trees has
average degree less than six. Unless only one vertex remains, some vertex
has degree between three and five. Lemma~\ref{remove} gives the result
by induction.

For $p\ge5$ and $n\le p+1$, use the integral incidence columns as a lift
modulo $p^2$. A maximal forest of any sublist spans it over $\Z$, by
expressing every other edge as a signed path sum. The forest extends to
a spanning tree, whose reduced incidence matrix has determinant $\pm1$
by successive deletion of leaves. The span of the sublist is therefore
a direct summand of unchanged rank, so Proposition~\ref{criteria}(iii)
gives a reserve. In all cases Lemma~\ref{single} allows one specified
edge to be included.

\casehead{Lists}
Statement (ii) is Lemma~\ref{reserve} for the reserve $T$, with the demands at the vertices
other than the root as target. The demand at the root is then met as well, because the net
outflows of any $z$ sum to zero.

\casehead{Orientations}
An orientation of $G$ is given by the indicators $\varepsilon_e\in\{0,1\}$ of the edges
that are reversed with respect to the reference orientation. Reversing an edge from $u$ to
$v$ lowers $d^+(u)$ and raises $d^+(v)$ by one. Hence the outdegrees of the new orientation
are $d^+_{\rm ref}(v)-(A\varepsilon)_v$ at the vertices other than the root. A
preorientation of $T$ prescribes $\varepsilon_e$ on $T$. By the list assertion, with the lists
$\{0,1\}$ off $T$, the system $A\varepsilon=d^+_{\rm ref}-b$ has a solution. The congruence
at the root follows, since the outdegrees of an orientation sum to $|E(G)|$. The $2^n$
preorientations of $T$ give distinct orientations. This proves (i).

\casehead{Labelings}
Put $\phi(v_0)=0$ and regard the other labels as variables $X_1,\ldots,X_n$. The polynomial
$\prod_{uv}(X_v-X_u-a_{uv})$, over the edges of $G-T$, has degree $n(p-1)$, and its top part
is $\pm P_{A\del T}$. The coefficient $\tau_n$ of this top part is nonzero, so the top part
is nonzero modulo $p$th powers. By Lemma~\ref{grid} the polynomial is nonzero at some point
of $\F_p^n$, which is the required labeling. \qed

\begin{remark}
For graphs with any number of vertices one can use Theorem~\ref{two} instead. Suppose that
some edges have been assigned values and that the remaining edges contain two edge-disjoint
spanning trees. Then for $q\ge4$, $q\ne5$, all compatible demands over $\F_q$ can be met
while one prescribed value is avoided on each remaining edge, together with any $q-4$ further
affine hyperplanes that are proper on the remaining solution space. Indeed the assigned
edges translate the demands, and Theorem~\ref{two} applies to the incidence matrix of the
remaining edges and to the product of the additional equations.
\end{remark}

\goodbreak
\subsection{Graphs with a spanning-tree deficit}\label{sec:graphloss}
Let $G$ be a connected loopless multigraph on $n+1$ vertices. Include
the one-part partition in the maximum
\[
      D_p=\max_{\mathcal P}\{p(|\mathcal P|-1)-e_G(\mathcal P)\},
\]
where $e_G(\mathcal P)$ counts edges between distinct parts.

\begin{cor}\label{graphloss}
Suppose $p\in\{2,3\}$ or $n\le p+1$. There is a set $J$ of
$(p-1)n-k$ edges with
$0\le k\le\floor{(p-2)D_p/(p-1)}$ whose product of reduced incidence
forms survives modulo $p$th powers. For $p=3$, after prescribing
arbitrary signs on $E\del J$, at least $2^k3^{n-k}$ of the $3^n$
balanced boundaries extend to orientations of $G$.
\end{cor}
\begin{proof}
By matroid union~\cite{Edmonds} a largest union $B$ of $p$ disjoint
forests has size $pn-D_p$. Indeed its size is the minimum of
$|E\del A|+p\operatorname{rank}(A)$ over edge sets $A$.
Use the component partition of $A$ in one direction and the edges
internal to a partition in the other. Maximality makes $B$ connected,
since an edge joining two components could be added. Complete the
forests to trees by adding $D_p$ labelled edges. This also proves
that $D_p$ is the minimum number of additions needed to pack $p$ trees.
The proof of Theorem~D supplies a reserve. Delete the additions and
apply Theorem~E to $B$, treating the edges outside $B$ as a further
translation. At three use the lists $\{1,-1\}$ in a reference orientation.
\end{proof}

In particular $D_3\le1$ gives a single set of $2n$ edges that can
complete arbitrary values elsewhere for every boundary. We can say
more about the first two positive degrees.

\begin{prop}\label{graphlow}
At $p=3$ one may choose $J$ in Corollary~\ref{graphloss} so that the
following statements hold for the signed count as a function of the
original boundary $\beta$, with the signs outside $J$ fixed.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $k=1$, the count is a nonzero linear functional independent
of the fixed signs.
\item If $D_3=4$ and $k=2$, the spanning subgraph with edge set
$E\del J$ has three components $A,B,C$. They can be named so that
there is no edge of $G$ between $A$ and $C$. The signed count has the
form $u\beta(A)\beta(C)+w$ for constants $u\ne0$ and $w$ independent
of the fixed signs. Thus at least $4/9$ of the boundaries extend
\emph{every} sign assignment on $E\del J$.
\end{enumerate}
\end{prop}
\begin{proof}
Start with the sublist $J_0$ of the proof of Theorem~E on the union
of forests, here denoted by $B_0$. Enlarge $J_0$ maximally in the
whole graph. For $F=E\del J$ we still have
$a=\operatorname{rank}(F)\ge |B_0\del J|\ge n-D_3+k$, since
$B_0\del J$ is a forest. Using a basis of $F$ in the degree
argument gives $2n-k\ge n+a$ and the same bound on $k$.
In those coordinates the top part of the signed count is independent
of translations by $F$. Before translation, simultaneous reversal of
the signs on $J$ gives $s(-y)=(-1)^ks(y)$. This proves (i).

In (ii) both inequalities force $a=n-2$. The only surviving monomial
in $P_J$ has exponents $(2,\ldots,2,1,1)$. The final two basis edges
join the three components as a path $A,B,C$. For every edge $e$ of
$G$, $L_{u_e}^2P_J=0$, by maximality for $e\in F$ and by the cube
relation for $e\in J$. Thus the product of the final two coordinates
of $u_e$ is zero, since the mixed term has coefficient two. An edge
from $A$ to $C$ would have both entries nonzero.
The final two coordinates of a boundary are, up to sign, its sums on
$A$ and $C$, as is seen by summing the incidence equations there.
These coordinates are unchanged by the fixed signs. Formula
\eqref{eq:signedtop} and even parity give the assertion. At least four
of the nine possible pairs of sums give a nonzero value.
\end{proof}

For $K_4$ we have $D_3=3$. The zero boundary is impossible because
every vertex would have to be a source or a sink. With root $4$ and
edge $12$ omitted, the product for the other five edges is, up to sign,
\[
 X_1X_2X_3(X_1-X_3)(X_2-X_3)=
 X_1^2X_2^2X_3-X_1^2X_2X_3^2-X_1X_2^2X_3^2
 \quad\text{modulo cubes}.
\]
The test is a nonzero multiple of $\beta_3-\beta_1-\beta_2
=\beta_4-\beta_3$ in $\F_3$. Omitting in turn $12,13,23$ detects
every nonzero boundary, since equal entries and zero sum force zero.
In general a zero signed count alone does not imply infeasibility.

\subsection{Counting trees in an ordered graph}
\begin{theorem}\label{trees}
For $n\ge2$, start with $p-1$ edges between $v_0$ and $v_1$. Join each
$v_i$, $2\le i\le n$, to earlier vertices by $p$ edges, $m_{ij}$ of
them to $v_j$, with $\max_{j<i}m_{ij}<p$. Add one distinguished edge
between any two distinct vertices. The number of reserves avoiding
this edge is at least
\[
               (p-1)\prod_{i=2}^n\Bigl(p-\max_{j<i}m_{ij}\Bigr).
\]
Each of these trees has all three properties of Theorem~D.
\end{theorem}
\begin{proof}
Call the edges other than the distinguished one ordinary. For each $i\ge1$ choose an
ordinary edge joining $v_i$ to an earlier vertex $v_{j_i}$. The $n$ chosen edges form a
spanning tree $T$, and different choices give different trees. With $X_0=0$,
\[
      \pm P_{A\del T}=H\cdot X_1^{p-2}\prod_{i=2}^n\Lambda_i,\qquad
      \Lambda_i=\prod_{\ell<i}(X_i-X_\ell)^{m_{i\ell}-\mathbf1_{\ell=j_i}},
\]
where $H\ne0$ is the form of the distinguished edge. The factor $\Lambda_i$ is monic of
degree $p-1$ in $X_i$ and involves no later variable.

We compute $\tau_n$ of this product by extracting the coefficient of $X_i^{p-1}$ for
$i=n,n-1,\ldots,2$ in turn. Put $H_n=H$. Suppose that before step $i$ the remaining
polynomial is $H_iX_1^{p-2}\prod_{2\le i'\le i}\Lambda_{i'}$, with $H_i$ a linear form in
$X_1,\ldots,X_i$. Write $H_i=aX_i+g$, where $g$ involves only earlier variables. The
variable $X_i$ occurs only in $H_i$ and $\Lambda_i$, and
\[
 [X_i^{p-1}]\,(aX_i+g)\Lambda_i=g+a\,[X_i^{p-2}]\Lambda_i
        =g+a\Bigl(X_{j_i}-\sum_{\ell<i}m_{i\ell}X_\ell\Bigr)=:H_{i-1}.
\]
After step $2$ the remaining polynomial is $H_1X_1^{p-2}$, where $H_1$ is a multiple of
$X_1$. Hence $T$ is a reserve if and only if $H_1\ne0$.

Now count the choices, for $i=n,\ldots,2$ in turn, that keep $H_{i-1}\ne0$ when $H_i\ne0$.
If $a=0$, then $H_{i-1}=H_i$ for every choice. If $a\ne0$, then $H_{i-1}=c+aX_{j_i}$ with
$c$ independent of the choice. The forms $0,X_1,\ldots,X_{i-1}$ are distinct, so at most one
vertex $v_j$ makes this zero, and at least $p-\max_jm_{ij}$ of the $p$ edges at $v_i$ keep it
nonzero. All $p-1$ choices at $v_1$ are admissible. This gives the stated number of reserves.
The deductions from a reserve in Theorem~D use no bound on $n$.
\end{proof}

\begin{prop}[A bound from a vertex order]\label{weighted}
Let $H$ be a loopless multigraph with root label zero and $n\ge1$ other
vertices. For each edge $e$ fix an orientation and forbid a set of $t_e$
differences in $\F_q$. Order the vertices with the root last. Let $b$
be the maximum, over all nonroot vertices, of the sum of $t_e$ on edges
from that vertex to later vertices, ignoring orientations. If $b<q$,
each nonzero test of degree $d\le q-1-b$ in the $n$ labels is nonzero
on at least $\mu_q(n,\sum_e t_e+d)$ allowed labelings.
\end{prop}
\begin{proof}
Use lexicographic order with the earliest vertex first. The leading
monomial of the product of all forbidden-difference factors has exponent
at each variable equal to the corresponding sum in the definition of $b$.
After multiplication by the highest part of the test, the leading
monomial still has all exponents below $q$. Apply Lemma~\ref{grid}.
\end{proof}

\begin{cor}[Vertex labels after deleting a given tree]\label{anytree}
Let $G$ be the union of $r+1$ edge-disjoint spanning trees, $r\ge1$.
Delete any one of the given trees and forbid at most $t$ differences on
each remaining edge. If $D=q-1-(2r-1)t\ge0$, the allowed vertex labelings
with root label zero determine every polynomial of degree at most $D$
in the other labels.
\end{cor}
\begin{proof}
The remaining graph is a union of $r$ forests, also after any number of
vertex removals. With $s\ge2$ vertices the degree sum is at most
$2r(s-1)$. Some nonroot vertex has degree at most $2r-1$ if the root is
not isolated. If it is isolated, the other vertices span at most $r(s-2)$
edges and the same conclusion follows. Remove such vertices successively
and use Proposition~\ref{weighted}.
\end{proof}

The same degree bound for graphic lists appears in
\cite[Proposition~8.3]{Graded}.

\subsection{Consequences for nowhere-zero \texorpdfstring{$3$}{3}-flows}\label{sec:flows}
We distinguish the number of extensions from the choice of edges
whose values can be fixed in advance.

\begin{cor}\label{flowcor}
Let $G$ be a loopless multigraph with vertex set $V$ and edge set $E$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every prime $p$ and prescribed outdegrees modulo $p$, if
a preorientation of $X\subseteq E$ extends, it has at least
$2^{\max\{0,|E|-|X|-(p-1)(|V|-1)\}}$ extensions. In
particular, if $G$ contains three edge-disjoint spanning trees, then for all
demands in $\F_3$ summing to zero there are at least $2^{|E|-2|V|+2}$
nowhere-zero $\F_3$-flows with these demands.
\item Suppose that $G$ is $6$-edge-connected, and let $X\subseteq E$ have at
most four edges. Every orientation of $X$ extends to an orientation of $G$
with $d^+(v)-d^-(v)\equiv\beta_v\pmod 3$ at every vertex, for every
$\beta\in\F_3^V$ with $\sum_v\beta_v=0$.
\end{enumerate}
\end{cor}
\begin{proof}
(i) Assume $V\ne\varnothing$, the empty case being immediate.
Use one bit for each of the $M=|E|-|X|$ free edges. Prescribed
outdegrees give affine equations over $\F_p$. Feasibility makes
one equation redundant since the sum of outdegrees is fixed.
The indicator of the remaining equations is a product of $|V|-1$
factors $1-L^{p-1}$ with $L$ affine. Reducing by $z_i^2=z_i$ gives
a nonzero multilinear polynomial of degree $d\le(p-1)(|V|-1)$.
Choose a degree-$d$ monomial. Every fixing of the $M-d$ variables
outside it preserves its nonzero coefficient, so at least $2^{M-d}$
assignments work. At three, the correspondence of signs and nonzero
field elements converts a net boundary $\beta$ to outdegrees
$2(\beta_v+\deg v)$. If the graph contains three disjoint spanning
trees, Theorem~D gives feasibility after orienting the extra edges
arbitrarily and adjusting the boundary.

(ii) Let $\mathcal P$ be a partition of $V$ into at least two parts. Every
part is joined to the others by at least six edges, so at least
$3|\mathcal P|$ edges join different parts, and at least
$3(|\mathcal P|-1)-1$ of them lie outside $X$. By the matroid union theorem
\cite{Edmonds}, the largest union of three edge-disjoint forests in $G-X$ has
$\min_A\bigl(|E(G-X)\del A|+3r(A)\bigr)$ edges, where $A$ runs over the subsets
of $E(G-X)$ and $r$ is the rank in the cycle matroid. For a given $A$ let
$\mathcal P$ consist of the vertex sets of the components of $(V,A)$. Then
$r(A)=|V|-|\mathcal P|$, and every edge joining different parts lies outside
$A$. Hence $|E(G-X)\del A|+3r(A)\ge3(|V|-1)-1$. Two of the three forests are
therefore spanning trees, and the third has at most two components. If it has
two, join them by a new edge $e$. The resulting graph $G'$ is a union of three
edge-disjoint spanning trees. Let $T$ be a tree of Theorem~D for $G'$ that
contains $e$ if $e$ was added, and fix any orientation of $T$. By
Theorem~D(i), applied to the outdegrees of $T$ plus prescribed ones, the graph
$G'-T$ has an orientation with any prescribed outdegrees modulo $3$ whose sum
is $|E(G'-T)|$. Now $G'-T$ is a subgraph of $G-X$. Orient $X$ as given and the
other edges outside $G'-T$ arbitrarily. Then orient $G'-T$ so that the
imbalances become $\beta$.
\end{proof}

For $|X|\le3$ the graph $G-X$ contains three edge-disjoint spanning trees, and
(ii) also follows from \cite[Theorem~8]{Modular}. See also
\cite[Theorem~12]{ModularOne}.

\section*{Finite checks}
The accompanying code verifies the deletion formula and classification
for all $32\,628$ deletion patterns with $q\in\{2,3,4,5,7,8,9\}$
and $1\le m<q$. It also checks the ternary support bounds on the
connected labelled simple graphs of orders two through five.
The proofs of Theorems~A--E are independent of these checks.


\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{3pt}
\bibitem{Alon} N. Alon, \emph{Combinatorial Nullstellensatz},
Combin. Probab. Comput. \textbf{8} (1999), 7--29.
\bibitem{AF} N. Alon and Z. F\"uredi,
\href{https://doi.org/10.1006/eujc.1993.1011}{\emph{Covering the cube by affine hyperplanes}},
European J. Combin. \textbf{14} (1993), 79--83.
\bibitem{ALM} N. Alon, N. Linial and R. Meshulam,
\emph{Additive bases of vector spaces over prime fields},
J. Combin. Theory Ser. A \textbf{57} (1991), 203--210.
\bibitem{AT} N. Alon and M. Tarsi, \emph{A nowhere-zero point in linear mappings},
Combinatorica \textbf{9} (1989), 393--395.
\bibitem{Grid} A. Bishnoi, P. L. Clark, A. Potukuchi and J. R. Schmitt,
\href{https://doi.org/10.1017/S0963548317000566}{\emph{On zeros of a polynomial in a finite grid}},
Combin. Probab. Comput. \textbf{27} (2018), 310--333.
\bibitem{Matrix} M. DeVos, \href{https://doi.org/10.1006/jcta.1999.3026}{\emph{Matrix choosability}},
J. Combin. Theory Ser. A \textbf{90} (2000), 197--209.
\bibitem{DeVos} M. DeVos,
\href{https://www.openproblemgarden.org/op/the_alon_tarsi_basis_conjecture}{\emph{The Alon--Tarsi basis conjecture}},
Open Problem Garden, 8 March 2007.
\bibitem{DMS} Z. Dvo\v{r}\'ak, B. Mohar and R. \v{S}\'amal,
\href{https://arxiv.org/abs/1708.09579}{\emph{Exponentially many nowhere-zero
$\mathbb Z_3$-, $\mathbb Z_4$-, and $\mathbb Z_6$-flows}},
Combinatorica (2019), arXiv:1708.09579.
\bibitem{Edmonds} J. Edmonds, \emph{Minimum partition of a matroid into independent
subsets}, J. Res. Nat. Bur. Standards Sect. B \textbf{69} (1965), 67--72.
\bibitem{Godsil} C. Godsil,
\href{https://www.math.uwaterloo.ca/~cgodsil/pdfs/bigGeom.pdf}{\emph{Geometry. Finite, real, imaginary}},
lecture notes, 2020, Corollary~17.9.2.
\bibitem{HLL} M. Han, H.-J. Lai and J. Li,
\href{https://doi.org/10.1002/jgt.22231}{\emph{Nowhere-zero $3$-flow and
$\mathbb Z_3$-connectedness in graphs with four edge-disjoint spanning trees}},
J. Graph Theory \textbf{88} (2018), 577--591.
\bibitem{Has} M. Hasanvand,
\href{https://arxiv.org/abs/1611.02231}{\emph{Tutte's $3$-flow conjecture in
$3$-tree-connected graphs}}, arXiv:1611.02231 (2016).
\bibitem{IMO} International Mathematical Olympiad,
\href{https://www.imo-official.org/problems/IMO2024SL.pdf}{\emph{Shortlisted Problems with Solutions}},
65th IMO, Bath, 2024, Problem N6, Solution 4, 108--109.
\bibitem{JLPT} F. Jaeger, N. Linial, C. Payan and M. Tarsi,
\emph{Group connectivity of graphs---a nonhomogeneous analogue of
nowhere-zero flow properties}, J. Combin. Theory Ser. B \textbf{56} (1992),
165--182.
\pagebreak
\bibitem{Modular} A. Jafari, \emph{The modular Nash--Williams theorem},
\href{https://arxiv.org/abs/2610.07034v4}{arXiv:2610.07034v4} (2026).
\bibitem{ModularOne} A. Jafari, \emph{Tree packing and the graphic Additive Base
Conjecture}, \href{https://arxiv.org/abs/2610.07034v1}{arXiv:2610.07034v1}
(2026), the first version of \cite{Modular}.
\bibitem{Graded} A. Jafari, \emph{The Alon--Jaeger--Tarsi conjecture and graded
injectivity for products of bases},
\href{https://hexagonmath.org/2612.04439v1}{Hexagon 2612.04439v1} (2026).
\bibitem{Strong} A. Jafari, \emph{The strong Alon--Tarsi basis conjecture in prime
characteristic},
\href{https://hexagonmath.org/2612.04492v1}{Hexagon 2612.04492v1} (2026).
\bibitem{Several} A. Jafari, \emph{A nowhere-zero point for several linear
mappings simultaneously},
\href{https://arxiv.org/abs/2608.23647v2}{arXiv:2608.23647v2} (2026).
\bibitem{Keevash} P. Keevash, \emph{A proof of the Additive Basis Conjecture},
\href{https://arxiv.org/abs/2612.28575}{arXiv:2612.28575} (2026).
\bibitem{LTWZ} L. M. Lov\'asz, C. Thomassen, Y. Wu and C.-Q. Zhang,
\emph{Nowhere-zero $3$-flows and modulo $k$-orientations},
J. Combin. Theory Ser. B \textbf{103} (2013), 587--598.
\bibitem{NW} C. St. J. A. Nash-Williams, \emph{Edge-disjoint spanning trees of
finite graphs}, J. London Math. Soc. \textbf{36} (1961), 445--450.
\bibitem{Thomassen} C. Thomassen, \emph{The weak $3$-flow conjecture and the
weak circular flow conjecture}, J. Combin. Theory Ser. B \textbf{102} (2012),
521--529.
\bibitem{Tutte} W. T. Tutte, \emph{On the problem of decomposing a graph into
$n$ connected factors}, J. London Math. Soc. \textbf{36} (1961), 221--230.
\bibitem{West} \emph{Nowhere-zero points in linear mappings}, REGS problem notes,
University of Illinois, 2010,
\href{https://dwest.web.illinois.edu/regs/nzmatrix.html}{Conjecture~2}.
\bibitem{Zhou} Z. Zhou, \emph{Additive bases in finite abelian $p$-groups via weighted Koszul complexes},
\href{https://hexagonmath.org/2612.03157v1}{Hexagon 2612.03157v1} (2026).
\end{thebibliography}
\end{document}